\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,geometry,microtype,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\DP}{\operatorname{Val}}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\LL}{|\mathcal I|}
\newcommand{\E}{\mathbb E}

\title{Approximation Algorithms for the\\ Storage Allocation Problem on a Path}
\author{Klaus Jansen, Kiel University, Germany}
\date{December 17, 2026}
\begin{document}
\maketitle
\begin{abstract}
In the storage allocation problem on a path (SAP), each task has a prescribed subpath, a demand and a profit. The objective is to select a maximum-profit subset of tasks and assign each selected task a fixed contiguous interval of addresses that respects the edge capacities and does not overlap the addresses of any simultaneously active task.
Our first two deterministic approximation algorithms give guarantees for arbitrary and uniform capacities, respectively.
For arbitrary edge capacities and any \(0<\varepsilon,\eta\le1\), we obtain a solution of profit at least \(\OPT/(1+\varepsilon)\) using capacities increased by a factor \(1+\eta\). The running time is \(\LL^{O(1)}n^{D^{O(T)}}\), where \(n\) is the number of tasks, \(\LL\) is the binary input length, \(D=\lceil128/\min\{\varepsilon,\eta\}\rceil\) and \(T=\lceil128/\varepsilon\rceil\). This yields a polynomial-time approximation scheme with resource augmentation. The main idea is a dynamic program that represents numerical load and the occupation of address cells separately. Randomized load rounding is followed by a deterministic reconstruction using conditional expectations.
For uniform capacities, we obtain a \((5/3+\varepsilon)\)-approximation in polynomial time without increasing the capacities. We combine four solutions, including a new dynamic program that simultaneously chooses the positions of tasks of nearly full height and allocates small tasks on both sides. A difference of fractional packing optima bounds the total loss over all capacity classes. For integral demands and polynomially bounded integral uniform capacity, we additionally obtain a quasipolynomial-time \((3/2+\varepsilon)\)-approximation by counting inherited tasks separately at each dyadic class of free heights. 
\end{abstract}

\section{Introduction}

Let \(G=(V_G,E_G)\) be a path. In the storage allocation problem on a path (SAP), each edge \(e\in E_G\) has capacity \(u_e\ge0\). Each task \(i\) has a nonempty subpath \(I_i\),
demand \(h_i>0\) and profit \(p_i\ge0\). We select a set of tasks and
assign each selected task a fixed bottom \(y_i\ge0\). We require
\(y_i+h_i\le u_e\) for all \(e\in I_i\). For selected tasks sharing an
edge, the intervals \([y_i,y_i+h_i)\) must be disjoint.
The maximum total profit of a feasible subset is denoted by \(\OPT\). An equivalent geometric interpretation places each task as an axis-parallel rectangle: the horizontal interval is prescribed by its subpath, while its vertical position may be chosen. Two rectangles whose horizontal intervals overlap in positive length cannot overlap vertically in positive length. In the augmented problem the algorithm may use
capacities \((1+\eta)u_e\), while \(\OPT\) always refers to the
original capacities. In the uniform problem every capacity is
the same and the output respects that capacity exactly.

Let \(\mathcal I\) denote the input instance and \(\LL\) its total binary length, including the explicitly given path, the task data and the accuracy parameters. Let \(n\) denote the original number of tasks. We use rational data and count bit operations. Instances with at most one task can be solved directly; in running-time estimates assume \(n\ge2\). In recursive calls or restricted instances we continue to use \(n\) as an upper bound on the number of tasks. For uniform capacity zero, no positive-demand task is feasible.
Normalize a positive uniform capacity to one by dividing all
demands by it, and rescale the final addresses. A factor-\(\alpha\) approximation for this maximization problem returns profit at least \(\OPT/\alpha\). A polynomial-time approximation scheme (PTAS) with resource augmentation returns profit at least \(\OPT/(1+\varepsilon)\) with augmentation \(1+\eta\) in polynomial time for each fixed \(\varepsilon,\eta>0\). It suffices to study parameters at most one, since a larger parameter can be replaced by one. Put \(T=\lceil128/\varepsilon\rceil\),
\(D=\lceil128/\min\{\varepsilon,\eta\}\rceil\),
\(a=1/D\) and \(\gamma=1/T\), for \(0<\varepsilon,\eta\le1\).

\begin{theorem}\label{main}
There is a deterministic algorithm for SAP on arbitrary capacity
profiles that obtains profit at least \(\OPT/(1+\varepsilon)\) with
capacities \((1+\eta)u_e\) in time
\[
                       \LL^{O(1)}n^{D^{O(T)}} .
\]
\end{theorem}

In particular, for fixed profit accuracy the exponent is
polynomial in \(1/\eta\). If \(\eta\ge\varepsilon\), the bound becomes \(\LL^{O(1)}n^{(1/\varepsilon)^{O(1/\varepsilon)}}\). The number of residue trials depends only on the profit accuracy. The spacing between successive
classes also accounts for the required capacity accuracy.

\begin{theorem}\label{uniform}
For uniform edge capacity and \(0<\varepsilon\le1\), there is a deterministic algorithm returning profit at least \(\OPT/(5/3+\varepsilon)\) under the original capacities. Its running time is \(\LL^{O(1)}n^{f(\varepsilon)}\) bit operations for a computable function \(f\) depending only on \(\varepsilon\).
\end{theorem}

Section~\ref{runtime} bounds \(f\) in terms of the level constant
of M\"omke and Wiese~\cite{mw15,mw}. More precisely, with \(D_u=\lceil10^4/\varepsilon\rceil\), the exponent is \(D_u^{O(D_u^2)}+O(q(a_u,\tau)\tau^{-2})\), where the level bound \(q\) and the relative-demand threshold \(\tau\) are defined in the uniform-capacity algorithm. The dependence on accuracy
is large in both results. Theorem~\ref{uniform} calls
Theorem~\ref{main} on a strip of reduced height. This use of
augmentation is paid for by a horizontal cut.

For integral demands and polynomially bounded integral uniform capacity we additionally derive a \((3/2+\varepsilon)\)-approximation with quasipolynomial running time (Theorem~\ref{thm:quasipoly}, Section~\ref{sec:integral}). This third approximation result is distinct from the polynomial-time guarantee of Theorem~\ref{uniform}; arbitrary binary-encoded capacity is not covered by the quasipolynomial statement. To the best of our knowledge, this unaugmented approximation guarantee for polynomially bounded integral uniform capacity has not previously been established.

\subsection{Related work}
SAP is NP-hard even for a single edge, since it then contains the knapsack problem. For arbitrary capacities, Bar-Yehuda, Beder and Rawitz~\cite{bbr} proved strong NP-hardness even with unit profits and when the maximum demand does not exceed the minimum edge capacity. Thus an FPTAS for this general unaugmented problem would imply \(\mathrm{P}=\mathrm{NP}\): on a unit-profit instance a relative error smaller than \(1/n\) determines the exact maximum number of tasks. This does not exclude a PTAS, nor does the argument exclude a scheme with resource augmentation.

For uniform capacities, Bar-Noy et al.~\cite{bny} obtained a 7-approximation. Bar-Yehuda et al.~\cite{bbcr} improved this to a randomized \((2+\varepsilon)\)-approximation and a deterministic 2.582-approximation. Chen, Hassin and Tzur~\cite{cht} studied integral demands and an integral uniform capacity \(C\). They gave an exact algorithm with running time \(O(n(nC)^C)\), and for integral demands bounded by a constant they obtained a \((e/(e-1)+\varepsilon)\)-approximation, where \(e\) in this expression is Euler's number. This last result is not an approximation for unrestricted uniform-capacity instances.

For arbitrary capacities Bar-Yehuda, Beder and Rawitz~\cite{bbr} obtained a \((9+\varepsilon)\)-approximation. They also obtained a \((4+\varepsilon)\)-approximation when each demand is at most a sufficiently small constant fraction of its bottleneck capacity. M\"omke and Wiese~\cite{mw15} improved the general approximation ratio to \(2+\varepsilon\) and developed an exact pseudopolynomial algorithm when every demand is a sufficiently large fraction of its bottleneck capacity. Their later work~\cite[Theorems 1 and 2]{mw} gives a \((1.997+\varepsilon)\)-approximation in quasipolynomial time when nonuniform integral capacities are quasipolynomially bounded, and \(63/32+\varepsilon\) in polynomial time under uniform capacity.
The leading constant in Theorem~\ref{uniform} is smaller by
\(63/32-5/3=29/96\). We use the distinction in that work between
demands that are large and small relative to the remaining space.
The bounded-level result needed for large relative demands is
stated precisely in Section~\ref{jam}.

M\"omke and Wiese~\cite[Theorem 3]{mw} gave a polynomial-time
\((3/2+\varepsilon)\)-approximation and a quasipolynomial-time
\((1+\varepsilon)\)-approximation for SAP with resource augmentation.
We use their idea of separating the bottleneck classes by gaps.
Theorem~\ref{main} replaces the quasipolynomial running time of their approximation scheme by a polynomial running time for fixed \(\varepsilon,\eta\). The capacity increase is essential to our proof.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}llll@{}}
\hline
Capacity profile & Approximation & Running time & Reference\\
\hline
Arbitrary & \(9+\varepsilon\) & Polynomial & \cite{bbr}\\
Arbitrary & \(2+\varepsilon\) & Polynomial & \cite{mw15}\\
Bounded nonuniform\(^*\) & \(1.997+\varepsilon\) & Quasipolynomial & \cite{mw}\\
Arbitrary, augmented & \(3/2+\varepsilon\) & Polynomial & \cite{mw}\\
Arbitrary, augmented & \(1+\varepsilon\) & Quasipolynomial & \cite{mw}\\
Arbitrary, augmented & \(1+\varepsilon\) & Polynomial & Theorem~\ref{main}\\
Uniform & \(2+\varepsilon\) (randomized) & Polynomial & \cite{bbcr}\\
Uniform & \(63/32+\varepsilon\) & Polynomial & \cite{mw}\\
Uniform & \(5/3+\varepsilon\) & Polynomial & Theorem~\ref{uniform}\\
Bounded integral uniform\(^{**}\) & \(3/2+\varepsilon\) & Quasipolynomial & Theorem~\ref{thm:quasipoly}\\
\hline
\end{tabular}
\caption{Comparison of approximation algorithms for SAP. Accuracy and augmentation parameters are fixed in the running-time column. \(^*\) Nonuniform integral capacities bounded by a quasipolynomial in the number of tasks. \(^{**}\) Integral demands and uniform integral capacity polynomially bounded in the number of tasks.}\label{tab:comparison}
\end{table}

In unsplittable flow on a path (UFP) the sum of the selected demands
on each edge is constrained. A fixed interval of addresses is not
required. Grandoni et al.~\cite{gmwz17} developed a technique to create slack by discarding tasks and obtained PTASs for several special cases of UFP, including the case in which all tasks share a common edge. Grandoni, M\"omke, Wiese and Zhou~\cite{gmwz} obtained a \((5/3+\varepsilon)\)-approximation for UFP by using boxes for small tasks. Grandoni, M\"omke and Wiese~\cite{gmw21} then gave a \((1+\varepsilon)\)-approximation with running time \(n^{O_\varepsilon(\log\log n)}\), using augmentation and a reduction back to the original capacities. Their randomized game at SODA 2022~\cite{gmwgame} gave the ratio \(1+1/(e+1)+\varepsilon\); the subsequent STOC 2022 paper~\cite{gmw} obtained a PTAS for UFP without augmentation. The latter game for the augmented uniform case, the order in which tasks are considered, and the two deletion tests in the conversion of a strategy to a solution are central to our proof. The first paper introduces randomized load rounding; our extension additionally retains geometric occupation and a cell assignment for each task. The UFP algorithms alone cannot ensure contiguity of the allocated addresses.

More recently Doron-Arad, Grandoni and Kulik~\cite{dgk} obtained parameterized approximation schemes for UFP and its bag-constrained variant when the number of edges is a parameter. They also established the nonexistence of a parameterized FPTAS for UFP unless \(\mathrm{FPT}=\mathrm{W[1]}\). Wiese~\cite{wiese17} had previously ruled out an EPTAS even for cardinality UFP under the same assumption. Their results concern load feasibility rather than fixed contiguous addresses. In particular, a lower bound for UFP need not automatically apply to SAP or to the augmented setting. We give the arguments for the version needed
here, including different small demands, the choice of a cell, and
the occupation of several consecutive cells by one large task.
For the packing of small tasks we use the principle of Buchsbaum
et al.~\cite{bk}. Appendix~\ref{sec:box} gives a constructive bound
with an explicit threshold.

For dynamic storage allocation (DSA) the set of requests is prescribed and the objective is minimum height. Kierstead~\cite{kierstead} obtained a 6-approximation and Gergov~\cite{gergov96,gergov99} subsequently obtained 5- and 3-approximation algorithms. Buchsbaum et al.~\cite{bk} gave a \((2+\varepsilon)\)-approximation and a constructive upper bound of \(L(1+O((h/L)^{1/7}))\), where \(L\) is the peak load and \(h\) the maximum task height. The pointwise packing bound in Appendix~\ref{sec:box} refines this small-demand estimate for the present algorithms. In contrast to DSA, our two main results permit omission of tasks of small total profit.

For Round-SAP every task must be served, and one minimizes the number of copies of the path. Kar, Khan and Wiese~\cite{round} gave a randomized \(O(\log\log n)\)-approximation for general capacities, an asymptotic \((2+\varepsilon)\)-approximation for uniform capacity, and an \(O(1+\log\log(1/\eta))\)-approximation under \((1+\eta)\)-resource augmentation for small \(\eta>0\). They excluded an asymptotic PTAS even for uniform capacity unless \(\mathrm{P}=\mathrm{NP}\). Our extension to a fixed number of
copies in Section~\ref{copies} maximizes profit with augmentation.
It does not require that every task be served.

The fixed subpaths matter as well. In time-window UFP one
chooses where to run each selected task within a time window.
Armbruster et al.~\cite{tw} proved APX-hardness even for unit profits and windows spanning the whole path; they also gave quasipolynomial-time approximations with augmentation, of ratio \(2+\varepsilon\) for general windows and \(1+\varepsilon\) for identical windows. Our state description
uses the prescribed order of the endpoints, which this variant
does not supply.

\subsection{Main ideas}
\paragraph{Why randomized rounding?}
A budget function describes how much numerical load is still available at each slot of an address cell. A naive deterministic representation may need a distinct breakpoint for each previously selected task. Even geometric rounding of the contributions from \(O(\log n)\) recursion levels can give \(O(\log\log n)\) breakpoints and a quasipolynomial number of table entries. We instead split the remaining range whenever a fixed positive charge is made. On the right part of its interval a small task of discretized demand \(d_i\) has charge \(\delta\) with probability \(d_i/\delta\), and zero otherwise. The expected charge equals \(d_i\). A zero charge leaves the budget unchanged; a positive charge is followed by a split. The right budget is nonincreasing and takes values on a coarse mesh, so its number of pieces depends only on accuracy. The left budget has the same piece bound because subsequent suffix payments create no new pieces.

A zero charge is not a zero-size rectangle. A small task that pays zero on slots 1 through 5 can geometrically conflict with a later large task requiring the whole cell on slots 2 through 4. We record a separate forbidden prefix to prevent this conflict. The discrepancy between numerical charge and demand is then controlled probabilistically and repaired by deleting a small total profit. The random outcomes are ultimately fixed deterministically. This separation is the key idea of the augmented scheme.

\paragraph{Using the scheme within the original height.}
The uniform algorithm first separates tasks that nearly fill
the strip. They are disjoint in time. Between them we can use
solutions computed in a narrower central strip. A task crossing
one of the nearly full rectangles is confined to one side.
The algorithm represents the choices of rectangles by a path
in a layered graph. To sum the losses over different scales, we compare the optimum fractional packing values at two capacities for the same global list of tasks, so that the increments telescope. A recursion at marked slots handles tasks
whose demands are large relative to the free height. For the
other tasks we adapt the game to choose a graph path while
allocating both sides. A difference of fractional optima bounds
the profit loss over many scales.

\paragraph{Organization.}
Sections~\ref{alg}--\ref{finish} prove Theorem~\ref{main}.
Section~\ref{copies} extends it to identical copies.
Section~\ref{choices} gives the four choices and the weighted
estimate for Theorem~\ref{uniform}. Section~\ref{jam} handles
one side. Sections~\ref{graph}--\ref{analysis} handle both sides.
Section~\ref{runtime} completes the time bound.
Appendix~\ref{sec:box} gives the small-demand packing algorithm.

\section{The algorithm with resource augmentation}\label{alg}

We describe the algorithm first, and then prove its correctness. A cell is a fixed interval of addresses of width \(w\). The algorithm uses a randomized recursion, called the game below, to construct a set of tasks and associate each with one or more cells. A table entry (also called a state) describes the remaining tasks, the remaining numerical budget of each cell and the positions at which a cell may not be used by a task requiring a whole cell. The output of the dynamic program is a policy specifying the maximizing decision for every reachable state.

The main steps are as follows.
\begin{enumerate}
\item Remove individually infeasible tasks and tasks of zero profit. Partition the remaining tasks according to their bottleneck capacities. Enumerate the \(T\) residue classes to omit, creating separated blocks of capacity classes.
\item For each nonempty block, enumerate \(T\) widths. For a fixed width reserve consecutive cells for sufficiently large tasks and assign sufficiently small tasks to individual cells. Omit tasks of intermediate size.
\item For this block and width evaluate the game by dynamic programming (Section~\ref{game}). Use the maximizing policy and the conditional expectation procedure in Section~\ref{profit} to fix the outcomes of all random choices.
\item Apply the two deletion tests in Section~\ref{algorithmrepair}, and construct actual addresses by the small-request packing algorithm of Appendix~\ref{sec:box}. Keep the best width for each block.
\item Translate the block solutions to disjoint address ranges and return the most profitable solution over all residue choices.
\end{enumerate}
The optimal solution, random translations of it and the fractional sampling used in the analysis are not inputs to these steps. They will be used solely to prove the approximation guarantee.

\subsection{Parameters and a running example}
Table~\ref{tab:params} summarizes the parameters used in the augmented scheme. Their definitions and purpose are given in the following subsections. In particular \(w\) is a length in the original address space; all budgets inside a cell are measured in units of \(w\).
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\hline
Symbol & Value & Purpose\\\hline
\(T,\gamma\)&\(\lceil128/\varepsilon\rceil,1/T\)& Number of residue and width trials\\
\(D,a\)&\(\lceil128/\min\{\varepsilon,\eta\}\rceil,1/D\)& Capacity and accuracy parameters\\
\(U,V\)&\(D^j,D^{j+T-1}\)& Endpoints of a capacity block\\
\(\rho(a)\)& see Appendix~\ref{sec:box}& Small-request packing threshold\\
\(\delta,\beta\)&\(a^5,\min\{\delta/4,\rho(a)/4\}\)& Positive charge; small demand cutoff\\
\(B_w,w\)&\(\lceil2/(a\beta)\rceil,aUB_w^{-j'}\)& Width ratio and current width\\
\(F\)&\(\lfloor(1+5a)V/w\rfloor\)& Number of address cells\\
\(K,g,z\)&\(1+4a,a\delta/(8F),g/n\)& Initial budget and two meshes\\
\(d_i\)&\(z\lceil h_i/(wz)\rceil\)& Discretized demand of a small task\\
\(\pi\)&\(2e^{-D^3/8}\)& Bound on a fixed-slot failure probability\\
\hline
\end{tabular}
\caption{Parameters of the augmented algorithm.}\label{tab:params}
\end{table}

Consider three cells of width \(w\). An explicit task needing height between \(w\) and \(2w\) would occupy two adjacent cells (in the actual algorithm explicit tasks are much taller than this illustrative scale). A small task can share one cell with other small tasks. If a small task occupies the first cell but has zero numerical charge, a later explicit reservation of that cell is nevertheless forbidden. Figure~\ref{fig:cells} illustrates the distinction; it is not drawn to scale.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{0.8mm}
\begin{picture}(142,51)
\put(0,7){\framebox(62,30){}}
\put(0,17){\line(1,0){62}}
\put(0,27){\line(1,0){62}}
\put(9,8){\rule{32\unitlength}{3\unitlength}}
\put(12,2){\makebox(45,4){small task, charge zero}}
\put(80,7){\framebox(62,30){}}
\put(80,17){\line(1,0){62}}
\put(80,27){\line(1,0){62}}
\put(89,8){\rule{32\unitlength}{3\unitlength}}
\put(103,7){\framebox(17,20){\(\times\)}}
\put(82,2){\makebox(60,4){conflicting explicit task}}
\put(0,40){\makebox(62,5){Three address cells}}
\put(80,40){\makebox(62,5){Selection prohibited}}
\end{picture}
\caption{The small task has zero numerical charge but still occupies positive space. The later rectangle cannot reserve the same cell. The horizontal axis represents slots.}\label{fig:cells}
\end{figure}

\subsection{Capacity classes and slots}
For each task \(i\), define its bottleneck capacity \(b_i=\min_{e\in I_i}u_e\). Discard tasks with zero profit or \(h_i>b_i\).
Return the empty set if none remain. Put a task in class \(j\) if
\(D^j\le b_i<D^{j+1}\), allowing negative \(j\). For each of the \(T\)
residues modulo \(T\), omit that residue and break the retained
classes into blocks of \(T-1\) consecutive class indices. Only
blocks containing tasks need to be processed. In a block beginning
at \(j\) write
\[
                 U=D^j,\qquad V=D^{j+T-1}.
\]
An edge used by a task in the block has capacity at least \(U\).
Use \(v_e=\min(u_e,V)\) in this block. Every feasible original
task has top at most its own bottleneck \(b_i<V\), so truncation
preserves the restriction of any original solution.

For the interval order use distinct event positions. Sweep the
original edges from left to right. At each edge first introduce
its starting tasks one at a time and then remove its ending tasks
one at a time. Number these events consecutively. Write
\([l_i,r_i]\) for the inclusive interval from introduction to
removal, and call an event position a slot. The intervals intersect
exactly when the original tasks share an edge. On each original edge containing events, its entire active set is present together at the slot after all introductions and before any removals (if there are no introductions, use the first removal). Each set at a slot is contained in the active set on the corresponding edge.
If an edge has no event and a nonempty active set, that entire set is contained in the active set at an event slot elsewhere: take the last introduction of a task active on the edge. For all purposes involving load and pairwise conflicts, the event slots therefore suffice (and every event slot is associated with an original edge). Thus loads and conflicts can be checked on at most \(2n\) slots. All height eligibility tests still use the original
bottlenecks. In particular no perturbation of a capacity is needed
to break ties.

\subsection{Address cells and task types}
Recall that \(a=1/D\). Use the small-demand threshold \(\rho(a)=a/(2\cdot10^8(32D)^4\lceil\log_2(64D)\rceil)\).
Appendix~\ref{sec:box} proves that if every demand is at most
\(\rho(a)\) times the peak simultaneous load, all tasks fit in
height at most \((1+a)\) times that peak. Set
\[
 \delta=a^5,\qquad \beta=\min\{\delta/4,\rho(a)/4\},
 \qquad B_w=\lceil2/(a\beta)\rceil .
\]
Try each of the \(T\) widths \(w=aU B_w^{-j'}\) for \(0\le j'<T\).
The cells are \([kw,(k+1)w)\) for nonnegative integers \(k\) with
\((k+1)w\le(1+5a)V\). Write \(F=\lfloor(1+5a)V/w\rfloor\) for their number. A cell can be
used by task \(i\) only if its top is at most \((1+5a)b_i\).
The alternatives within one width trial are as follows.
\begin{itemize}
\item An \emph{explicit} task has \(h_i\ge w/a\). It may use any
\(\lceil h_i/w\rceil\) consecutive eligible cells. It excludes every
other task from these cells throughout its interval.
\item A \emph{small} task has \(h_i\le\beta w\). It may use one
eligible cell shared with other small tasks.
\item Omit all intermediate tasks in this trial. Every other task
may also be omitted.
\end{itemize}

From now on measure loads in units of \(w\) within each cell. The
initial numerical budget per cell and the two meshes are
\[
      K=1+4a,\qquad g=\frac{a\delta}{8F},\qquad z=\frac{g}{n}.
\]
For a small task let \(d_i=z\lceil h_i/(wz)\rceil\).
Then \(d_i\le\beta+z\le\delta\), and the total increase in load
at any slot is at most \(nz=g\). Since \(1/g=8FD^6\), the numbers \(K/g=8FD^5(D+4)\) and \(\delta/g=8FD\) are integers; hence \(K\) and \(\delta\) are multiples of \(g\). Explicit tasks are charged \(K\) in every
cell they occupy.

\subsection{A game on two consecutive ranges}\label{game}
The dynamic program maximizes expected profit before deletions.
Selecting a small task gives its full profit for either outcome of
a coin. The coin changes how much budget is consumed. The algorithm
will eventually fix all outcomes deterministically.

Use inclusive slot ranges \(L=[s,b-1]\) and \(R=[b,c]\), with \(L\)
possibly empty. The tasks remaining in a state are precisely
\begin{align*}
 &s\le l_i<b,\qquad b\le r_i\le v
       &&\text{(boundary tasks)},\\
 &b\le l_i\le r_i\le c
       &&\text{(inner tasks)},
\end{align*}
where the cutoff \(v\le c\) applies only to boundary tasks.
Initially \(s=b=1\) and \(v=c\) is the last event position.
The task list here consists only of the eligible size classes of
the current trial. An empty task set has value zero. For each cell the state stores
the following data.
\begin{enumerate}
\item A nondecreasing remaining budget on \(L\), in multiples of \(z\),
and a nonincreasing remaining budget on \(R\), in multiples of \(g\).
Both have values in \([0,K]\) and initially the budget is \(K\).
\item A prefix on each range which is forbidden to explicit tasks.
Both prefixes are initially empty. A forbidden position remains
available to small tasks subject to the budget.
\end{enumerate}
Formally a table entry is
\[
 \sigma=(s,b,c,v;(f_k^L,f_k^R,\Phi_k^L,\Phi_k^R)_{k=0}^{F-1}),
\]
where \(f_k^L:[s,b-1]\to z\mathbb Z\cap[0,K]\), \(f_k^R:[b,c]\to g\mathbb Z\cap[0,K]\) are the budget functions and \(\Phi_k^L,\Phi_k^R\) are the forbidden prefixes of their domains. The cutoff may be smaller than \(b\), meaning no boundary tasks remain. An empty right range is terminal. Ranges with the lower endpoint exceeding the upper endpoint are empty and carry no data. At the root \(s=b=1\), \(c=v\) is the last event position, and all budgets equal \(K\).
We write \(\DP(\sigma)\) for the maximum expected additional profit, before deletions, of a legal procedure starting at this table entry.

\paragraph{Which task is considered.}
If a boundary task exists take the one with greatest \(r_i\).
Otherwise take the inner task with smallest \(l_i\). In the latter
case forget \(L\) and the slots of \(R\) strictly before \(l_i\).
Write \(u_i=b\) in the boundary case and \(u_i=l_i\) in the inner
case. The part subject to the coin is \(P_i=[u_i,r_i]\).

\paragraph{Omission and selection.}
Omission always gives the continuation on the remaining tasks
without charges. For selection enumerate a permitted placement.
An explicit task must have budget \(K\) everywhere in its cells and
meet no forbidden position there. Charge \(K\) on its whole interval
and split as below. For a small task require at least \(d_i\) on
\([l_i,u_i-1]\) and at least \(\delta\) on \(P_i\) in its chosen cell.
Charge \(d_i\) on the first part. Independently of earlier outcomes,
charge \(\delta\) on \(P_i\) with probability \(d_i/\delta\) (up) and
zero otherwise (down). On a down outcome mark \(P_i\) forbidden
to explicit tasks in this cell. A down outcome continues without
a split. An up outcome splits.

\paragraph{Example.}
Suppose a small task is assigned to cell \(k\) with rounded demand \(d_i=\delta/4\) (when this is a mesh multiple) and right part \(P_i=[4,7]\). Assume its remaining budget on that part is at least \(\delta\). With probability \(1/4\) the algorithm subtracts \(\delta\) from the budget at slots 4 through 7 and divides the remaining task set at slot 7. With probability \(3/4\) the budget there is unchanged, but slots 4 through 7 are forbidden to explicit tasks in cell \(k\). The expected charge on each of these slots is exactly \(\delta/4=d_i\). On the second outcome, another small task may still use the cell if its numerical tests succeed, but a task requiring the whole cell cannot use it there. The separate forbidden-position information is necessary for this distinction.

After paying on \(L\), replace each remaining budget \(f(t)\) there
by \(\min_{t\le x\le b-1}f(x)\). Retain the forbidden prefixes.
For an inner task the old \(L\) has already been forgotten.

\paragraph{Updating the indices.}
For a boundary task put \((s',b',v')=(s,b,r_i-1)\). For an inner
task put \((s',b',v')=(l_i+1,l_i+1,c)\), since no other remaining
task starts at \(l_i\). Without a split the new state has indices
\((s',b',c,v')\), with all data restricted accordingly.

\paragraph{Dividing the budget after a split.}
Put \(p=r_i\) and \(A=[b',p]\). The first child takes all remaining
tasks ending at or before \(p\). The second takes all those ending
after \(p\). Their indices \((s,b,c,v)\) are respectively
\[
       (s',b',p,\min(v',p)),\qquad (b',p+1,c,c).
\]
The shared range \(A\) is the right range of the first child and
the left range of the second. For each cell let \(f\) be its
remaining budget on \(A\) after the charge. Enumerate a nondecreasing
function \(q\) on \(A\) in multiples of \(g\) with \(0\le q\le f\).
Give \(q\) to the second child and \(f-q\) to the first child on \(A\).
Elsewhere restrict the remaining budgets to the respective ranges.
Each child inherits the forbidden marks restricted to its ranges.
Empty ranges require no data. Play the first child before the
second. The second child's initial data are chosen at the split
and do not depend on the first child's outcomes.

\paragraph{Example of dividing the budget.}
Suppose after a charge the right range contains slots 4 through 10 and we split at slot 7, with shared range 4 through 7. In one cell let the remaining budget there be the constant \(K-\delta\). For illustration take the allocation to the second child to be \(0, g, g,2g\), respectively. These values are nondecreasing and at most \(K-\delta\). The first child receives \(K-\delta,K-\delta-g,K-\delta-g,K-\delta-2g\), a nonincreasing function. The second child stores the allocation as its left budget. This is just one of the enumerated divisions; the dynamic program chooses the best.

\begin{figure}[htbp]
\centering\setlength{\unitlength}{0.9mm}
\begin{picture}(138,49)
\put(5,8){\line(1,0){125}}
\put(5,42){\makebox(41,5){\(L=[s,b-1]\)}}
\put(46,42){\makebox(84,5){\(R=[b,c]\)}}
\put(5,16){\line(0,1){24}}\put(46,16){\line(0,1){24}}\put(90,16){\line(0,1){24}}\put(130,16){\line(0,1){24}}
\put(23,28){\rule{67\unitlength}{3\unitlength}}
\put(25,33){\makebox(65,4){chosen boundary task \(i\)}}
\put(15,21){\rule{54\unitlength}{2\unitlength}}
\put(62,21){\line(1,0){55}}
\put(93,25){\makebox(37,4){inner task}}
\put(46,16){\line(1,0){44}}
\put(46,12){\makebox(44,4){shared range}}
\put(5,2){\makebox(0,4){\(s\)}}\put(46,2){\makebox(0,4){\(b\)}}\put(90,2){\makebox(0,4){\(r_i\)}}\put(130,2){\makebox(0,4){\(c\)}}
\end{picture}
\caption{The selected boundary task has greatest end slot among the boundary tasks. On a positive charge, the shared range becomes the right range of the first child and the left range of the second.}\label{fig:split}
\end{figure}

\paragraph{Recurrence.}
The value of a split is the maximum sum of the child values over
all allowed divisions. The value of selecting an explicit task is
its profit plus this split value. For a small task use
\[
 p_i+(1-d_i/\delta)\,V_{\rm down}+(d_i/\delta)\,V_{\rm up},
\]
where the two continuation values include any maximization after
the outcome. The task's cell is fixed before the coin is tossed.
Maximize over omission and all legal selections. Store maximizing
choices, breaking ties in a fixed order. Every child has fewer
tasks, so this defines a finite dynamic program.

The following pseudocode collects the recurrence. The functions \textsc{Omit}, \textsc{Charge}, \textsc{Down} and \textsc{Children} perform exactly the index, mark and budget operations defined above. In particular the left suffix minimum is applied after a left payment, and both child states are fixed before either child is evaluated.
\begin{quote}\small
\begin{tabbing}
\hspace{1.3em}\=\hspace{1.3em}\=\hspace{1.3em}\=\kill
\textsc{Value}(\(\sigma\)):\\
\> If no remaining task, return zero.\\
\> Choose the next task \(i\) by the boundary/inner rule.\\
\> \(v_0\gets\DP(\textsc{Omit}(\sigma,i))\).\\
\> For every legal reservation of an explicit task: \\
\>\> \(v_0\gets\max\{v_0,p_i+\textsc{SplitValue}(\textsc{Charge}(\sigma,i,K),i)\}\).\\
\> For every legal cell of a small task: \\
\>\> Apply the exact left payment and suffix minimum, obtaining \(\sigma_L\).\\
\>\> \(v_d\gets\DP(\textsc{Down}(\sigma_L,i))\).\\
\>\> \(v_u\gets\textsc{SplitValue}(\textsc{Charge}(\sigma_L,i,\delta),i)\).\\
\>\> \(v_0\gets\max\{v_0,p_i+(1-d_i/\delta)v_d+(d_i/\delta)v_u\}\).\\
\> Return \(v_0\) and a maximizing decision.\\[2pt]
\textsc{SplitValue}(\(\sigma,i\)):\\
\> Enumerate every legal family of shared-range allocations \(q\).\\
\> For each division obtain \((\sigma_1,\sigma_2)=\textsc{Children}(\sigma,i,q)\).\\
\> Return the maximum of \(\DP(\sigma_1)+\DP(\sigma_2)\).
\end{tabbing}
\end{quote}
Induction on the number of remaining tasks proves that the recurrence is exact: an initial legal decision is one of the enumerated options, the children contain disjoint task sets, and the conditional expected continuation cannot exceed the sum of their optimal values. Conversely each maximizing option and its child policies realize that value. The state invariants and feasibility are proved next.

\subsection{From a strategy to a placement}\label{algorithmrepair}
In a play list selected tasks in the order just specified. In
a given cell the discrepancy increment of a selected small task is
\(d_i\) minus its charge on \(P_i\), at each slot of \(P_i\).
All other increments are zero. A prefix discrepancy is a sum
over an initial segment of the play. A cell and slot are called
bad if some prefix discrepancy there is at least \(a\).
Apply the following two tests to down tasks only, using the
original play for both tests.
\begin{enumerate}
\item Delete \(i\) if every slot of \([l_i,r_i]\) is bad in its cell.
\item Delete \(i\) if at \(u_i\) or \(r_i\) in its cell some prefix
of the play strictly after \(i\) has discrepancy at least \(a\),
starting the sum at zero immediately after \(i\).
\end{enumerate}
The first test removes a down task whose entire lifetime has a witnessed positive discrepancy. The second prevents a surviving down task from being followed by excessive additional discrepancy at either endpoint of its right part. These are the two deletion tests of~\cite{gmw} adapted to the
chosen cell. Neither an up task nor an explicit task is deleted.
Use the conditional expectation procedure of Section~\ref{profit}
to obtain a single play. Pack the surviving small tasks separately
in their cells by the appendix algorithm after padding to peak
\((1+12a)w\). Dilate the grid by \((1+a)(1+12a)\) and use the original
height of each explicit task within its dilated reservation.

For each block keep its most profitable resulting width trial.
Translate a block upwards by the sum of \((1+20a)V'\) over all
nonempty blocks below it in the chosen residue trial, where \(V'\)
denotes the corresponding upper endpoint. Return the best total
profit over all residue trials.

\paragraph{Terminology used in the analysis.}
A play is a complete execution of the policy, a history is a prefix of that execution, and a trace is the path in the recursion tree from the root to a table entry. A down or up outcome means charge zero or \(\delta\), respectively, on the right part of a selected small task. A comparison is a fixed feasible packing used only in the analysis. Whenever a task first enters the left range of a second child, we call the task inducing that split its creating task. The meaning of the subsequent group of boundary tasks is made precise in Lemma~\ref{order}.

\section{State invariants and geometric compatibility}\label{states}
We first justify the limited information retained by a state.
The bound on the number of steps is the reason this algorithm
will be polynomial for fixed accuracy.

\begin{lemma}\label{inv}
The task description is exact. Each budget function has at most
\(1+K/g\) constant pieces on its range and each forbidden set is a
prefix on that range.
\end{lemma}
\begin{proof}
After a boundary task the remaining boundary ends are strictly
smaller. After an inner task every remaining start is strictly
larger. At a split no old boundary task ends after \(p\).
The tasks ending after \(p\) therefore have starts at least \(b'\).
Of these, exactly those starting at or before \(p\) are boundary
tasks of the second child. This proves the index rules by induction.

On the right the chosen task uses a prefix after any unused
initial positions have been removed. A zero charge leaves the
budget unchanged and a positive charge separates that prefix by
a split. On \(A\) the same amount is subtracted at every position
of an affected cell. Subtracting the nondecreasing \(q\) then
preserves nonincrease. Every right budget is a multiple of \(g\).
The second child's left budget starts as \(q\), so it has at most
\(1+K/g\) pieces. Subsequent payments on this left range subtract
a constant from a suffix and take suffix minima. To see this explicitly, let \(f\) be the original nondecreasing function and suppose that a payment \(d\) begins at slot \(l\). After subtracting it and taking suffix minima the new function equals \(f(t)-d\) for \(t\ge l\), and \(\min\{f(t),f(l)-d\}\) for \(t<l\). It remains constant on every old constant piece, including the piece containing \(l\), whose new value is \(f(l)-d\). Consequently no new breakpoint appears. Every remaining boundary
task using a slot of the left range also uses all later slots
of that range. The suffix minimum therefore preserves any feasible
remaining allocation there. Finally a down outcome marks a prefix
of the remaining right range. Unions and restrictions used by the
algorithm preserve the prefix property.
\end{proof}

\begin{lemma}\label{geom}
In every play the total charge in a cell at a slot is at most \(K\).
No explicit rectangle conflicts with another selected task in
any cell, even before deletion.
\end{lemma}
\begin{proof}
At a split the child budgets sum to at most the remaining budget.
All charges are nonnegative, which proves the first assertion by
induction. A positive charge and an explicit charge \(K\) cannot
coexist. If a down task pays zero at a shared slot and is selected
before a later explicit task in its subtree, the mark forbids the
latter. If the explicit task is selected first, the remaining
budget is zero there, whereas the small task must pass a positive
budget test before its coin. In different branches, a child
containing an explicit charge must have been given all \(K\) units
there. The other child cannot pass a positive test. This covers
all pairs.
\end{proof}

\section{Discrepancy on a fixed slot}\label{prob}
The cells chosen by an optimal strategy depend on previous coins.
We therefore need concentration for adaptive choices, including
the part of a play after a given task.

\begin{lemma}\label{tail}
Fix a cell and a slot and condition on any history. Start summing
future discrepancy from zero. The probability that any such
prefix has absolute discrepancy at least \(a\) is at most
\[
                        \pi=2\exp(-D^3/8).
\]
In a complete play the sum \(A\) of discretized demands of all
small tasks using this cell and slot has \(\E A^2\le 9\).
\end{lemma}
\begin{proof}
Write \(S\) for the cumulative discrepancy and \(H\) for the cumulative
\(d_i\) from tasks for which this slot belongs to \(P_i\) in the given
cell. Each increment \(X\) of \(S\) from such a task has conditional
mean zero, \(|X|\le\delta\), and conditional second moment
\(d_i(\delta-d_i)\le\delta d_i\). The cell, the slot and the task
are known before its coin. The other steps have zero increment.
Since \(e^x\le1+x+x^2\) for \(|x|\le1\), we obtain
\[
 \E[\exp(\pm\theta X)\mid\text{history}]
 \le 1+\theta^2\delta d_i\le\exp(\theta^2\delta d_i)
       \quad\text{if }\theta\delta\le1.
\]
It follows by conditioning one step at a time that the expected
value of \(\exp(\pm\theta S-\theta^2\delta H)\) cannot increase.
Freeze the process on the first crossing of either barrier \(\pm a\),
or after all steps if none is crossed. Freezing preserves the
inequality, and the number of steps is bounded by \(n\).

At a crossing \(H\) equals the corresponding cumulative charges
plus \(S\), so \(H\le K+a+\delta\le2\) by Lemma~\ref{geom}.
For \(\theta=a/(4\delta)\) the exponential with the appropriate
sign is at least
\(\exp(\theta a-2\theta^2\delta)=\exp(a^2/(8\delta))\).
Both starting values are one. Markov's inequality and a union
bound give the result since \(a^2/\delta=D^3\).

For the full, unstopped process let \(Y\) be all small charges at
this cell and slot, including payments on the left. Then
\(A=Y+S\), \(Y\le K\) and \(\E A=\E Y\le K\). The cross terms in
\(\E S^2\) vanish by conditioning on the history before the later
increment. Hence \(\E S^2\le\delta\E H\le\delta K\) and
\(\E A^2\le2K^2+2\delta K\le9\).
\end{proof}

\section{Comparison with an optimal packing}\label{comp}
Fix a block and write \(P\) for its optimal profit under the
original capacities. We first lose a small amount of profit to
obtain a single width. We then compare the game with the
remaining packing.

\begin{lemma}\label{grid}
For some width trial there is a placement respecting the cell
eligibility rules, with profit at least \((1-2\gamma)P\). Explicit
placements have no conflicts, and in their absence each cell
has simultaneous small demand at most \(1+g\) in discretized units.
\end{lemma}
\begin{proof}
The open intervals \((\beta w,w/a)\) are disjoint over the \(T\)
widths, since \(1/(aB_w)<\beta\). The total optimum profit excluded
by these size intervals summed over the widths is at most \(P\).
Some width excludes at most \(P/T=\gamma P\).

Stretch the original vertical intervals by \(1+3a\) and translate all of them by the same uniform offset in \([0,w)\). The resulting envelope of task \(i\) has top at most \((1+3a)b_i+w\). An explicit reservation stays within this envelope. For a small task lying in one grid cell, the top of the containing cell can exceed the envelope top by less than another \(w\). Thus in either case the cell top is at most \((1+3a)b_i+2w\le(1+5a)b_i\), using \(w\le aU\le ab_i\). Round an explicit bottom up to the
grid and its original demand up to a multiple of \(w\).
These operations use less than \(2w\le2ah_i\) additional height,
so the resulting rectangle fits in the envelope.
For a small task the probability of straddling a grid boundary
is at most \((1+3a)h_i/w\le(1+3a)\beta\le a\).
By averaging, a translation exists with loss at most \(aP\)
from discarding such tasks. Assign every remaining small task
to its containing cell. An explicit reservation has grid-aligned ends and lies in its stretched envelope. If a small task is below that envelope, the grid-aligned explicit bottom is at least the upper boundary of the small task's cell. If the small task is above the envelope, the grid-aligned explicit top is at most the lower boundary of its cell. Thus no simultaneous explicit reservation intersects that cell. The stretched small intervals at a slot are disjoint and lie within the cell, so their original demands sum to at most \(w/(1+3a)\le w\). Rounding them up to the fine mesh adds at most \(nz=g\)
in cell units. Since \(a\le\gamma\), the two losses together are at most
\(2\gamma P\). The translation is only an existence argument.
\end{proof}

\paragraph{The comparison strategy.}
Fix the solution of Lemma~\ref{grid}. Select each of its tasks
in its designated position when the tests permit, omitting all
other tasks. At a split, for each cell and \(t\in A\) let \(H_2(t)\)
be the true charge needed by the second child's remaining
comparison tasks there. Count an explicit task as \(K\) and each
small task as \(d_i\). These tasks use suffixes of \(A\), so \(H_2\)
is nondecreasing. With \(f\) the residual budget on \(A\) after
the charge, give the second child
\[
          q(t)=\min\{f(p),\,g\lceil H_2(t)/g\rceil\}.
\]
This is an allowed choice since \(f\) is nonincreasing on \(A\).
The cap at \(f(p)\) is necessary on unfavorable outcomes.
Using the remaining comparison tasks in this definition never
requires anticipating their coins. A history-dependent strategy
can be used for a lower bound since the dynamic program maximizes
at each decision over all legal choices.

\begin{lemma}\label{miss}
Every comparison explicit task is selected. If a comparison small
task \(i\) is omitted, there has been a prefix of discrepancy at most
\(-a\) in its designated cell at the fixed slot \(r_i\).
\end{lemma}

\begin{proof}
\par\smallskip\noindent\textbf{Claim 1: the table dominates the comparison strategy.}\enspace The comparison uses a fixed task set and cell assignment. Although
its divisions can use more information than the state, they
are legal. More formally, for every history at a state with
\(m\) remaining tasks, the conditional continuation value of this
strategy is bounded by the table value. Induct on \(m\). At a split,
condition first on the chosen division, then on the complete first
play. The second starting state has not changed, so the inductive
bound for it applies after every first play. The expected sum
is therefore bounded by the sum of the two table values. At
a coin take the probability-weighted sum of the two bounds.
This argument also applies with graph constraints in
Section~\ref{word}.

\par\smallskip\noindent\textbf{Claim 2: the right budget and reservations.}\enspace Consider a state
while \(i\) is pending and \(t\) belongs to the part of its interval
still in the right range. In particular \(r_i\) is there.
Trace the recursion from the root to this state. On passing to
a second child the shared range becomes left and \(t\) lies strictly
beyond it. No task of the already played first child reached \(t\).
On passing to a first child with \(t\) in the right range, \(t\) lies
in the shared prefix and the reserved second-child value is
subtracted. Thus the remaining right budget at \(t\) equals \(K\)
less the charges of preceding individual selections there and
the reservations of the second children still to be played.
These reservations concern disjoint sets of tasks.

Each split on this trace which reserves a value at \(t\) charges
at least \(\delta\) in some cell at \(t\). Lemma~\ref{geom} summed
over the \(F\) cells bounds their number by \(FK/\delta\).
The excess of every reservation over its true requirement is
at most \(g\). Their total excess in any one cell at \(t\) is at most
\begin{equation}\label{loss}
             \frac{FK}{\delta}g=\frac{aK}{8}\le a/4.
\end{equation}
This count includes splits triggered in other cells.

\par\smallskip\noindent\textbf{Claim 3: comparison of earlier charges.}\enspace
Every earlier positive individual charge at \(t\) also covers
\(r_i\). Otherwise its split would have placed \(t\) outside the
present right range containing \(r_i\). Conversely a previously
processed task paying a charge at \(r_i\) had its right part
beginning no later than \(t\). Indeed, while \(i\) was inner,
a processed boundary task started its right part at the left
end of the old right range, and a processed inner task had
the earliest start. Once \(i\) became boundary, all tasks
processed in its own boundary group started their right part
at the same position. Completed first-child plays of earlier
second-child transitions ended strictly before the current
right range. This proves equality of the earlier individual
charges at \(t\) and \(r_i\). It also shows that all earlier small
tasks active at \(r_i\), including down tasks, cover \(t\) on their
right parts. These statements concern the play up to the current
state and exclude unplayed reservations.

\par\smallskip\noindent\textbf{Claim 4: the right test.}\enspace Suppose \(i\) is small and the discrepancy at \(r_i\) so far exceeds
\(-a\). The preceding individual charges in this cell at \(t\) are
at most the true demand of the preceding tasks at \(r_i\) plus
\(a\). There is no conflicting comparison explicit job. The true
demands just counted, the true requirements of the reserved
children at \(t\), and the still pending comparison demand \(H'(t)\)
in the present state are disjoint contributions to the comparison
load at \(t\). By Lemma~\ref{grid} and \eqref{loss}, the remaining
right budget is therefore at least
\begin{equation}\label{right}
 H'(t)+K-(1+g)-a-a/4\ \ge\ H'(t)+2a .
\end{equation}
In particular the right test succeeds if \(i\) is next.

\par\smallskip\noindent\textbf{Claim 5: the left test.}\enspace
Recall that a boundary task intersects both ranges and an inner task lies within the right range. An inner task has no left payment. A boundary task acquired its
left range at the unique split at which it passed to a second
child with \(l_i\le p<r_i\). Earlier second-child transitions
with \(p<l_i\) leave it inner. After it becomes a boundary
task, a split before its turn sends it to the first child and
preserves the left range. At that moment \(p\) was in
the right part of \(i\). Apply \eqref{right} at \(p\) immediately
before this split, assuming no prefix with discrepancy at most
\(-a\) at \(r_i\). The selected splitter either uses another cell
or charges at most \(\delta\) in this cell, since an explicit
conflict is impossible in the comparison. Thus after the charge
\(f(p)\ge H_2(p)\), using \(\delta\le2a\). As \(H_2(t)\le H_2(p)\)
throughout \(A\), the capped allocation \(q(t)\) covers the entire
true left requirement. All later payments there are exact and
the suffix minimum preserves the remaining requirement.
Hence the left test cannot fail under the stated hypothesis.

\par\smallskip\noindent\textbf{Claim 6: explicit tasks.}\enspace For an explicit \(i\), no other comparison task uses any of its
cells on its interval. There are no earlier charges, marks or
positive reservations there while \(i\) is on the right, since
rounding zero gives zero. At its possible transition to the
left, the budget at \(p\) in each of these cells remains \(K\),
and the allocation is \(K\) wherever \(i\) is needed. The same
exact left argument applies. The forbidden marks never exclude
a task of the comparison packing. This proves the lemma.
\end{proof}

Let \(G\) denote the game value for this width. By
Lemma~\ref{tail}, the omission probability for each fixed
comparison task is at most \(\pi\). Linearity of expectation gives
\begin{equation}\label{value}
                 G\ge (1-\pi)(1-2\gamma)P .
\end{equation}
We have not used a union bound over all tasks.

\section{Feasibility after deletions}\label{repair}
Fix a cell and suppress its index. We count discrepancy increments
only on the right parts \(P_i\). The left payments already equal the
discretized demands. A task in another cell or an explicit task
has zero discrepancy in the fixed cell. When taking the
\emph{retained discrepancy} of any segment of the play, keep only
the surviving tasks. This can only decrease the sum on a slot,
because both tests remove positive increments.

For a selected boundary task \(i\) call the splitter that first
sent it to a second child its \emph{creating task}. Its end is
\(u_i-1\). Let \(B_i\) be the prefix strictly before the creating
task. For a selected inner task let \(B_i\) be the entire prefix
before \(i\). We recall the two order properties of the UFP
game~\cite{gmw} in the present notation.

\begin{lemma}\label{order}
For each selected task \(i\) the following statements hold.
\begin{enumerate}
\item Every task in \(B_i\) whose right part intersects \([l_i,r_i]\)
has a right part containing \(l_i\). If that right part does not
contain all of \([l_i,r_i]\), the task had a down outcome.
Consequently the discrepancy of \(B_i\) is nonincreasing on
\([l_i,r_i]\). The same holds for any subset of \(B_i\).
\item If \(i\) is boundary, the tasks after \(B_i\) and before \(i\)
which contribute at any point of \(P_i\) are earlier boundary
tasks processed with the same \(u_i\) and with ends greater than
\(r_i\). Once the first such boundary task is considered, every
selection up to \(i\) in this group covers \(P_i\) on its right part.
\end{enumerate}
\end{lemma}
\begin{proof}
Before the creating split, \(i\) is inner. While it is still pending
as an inner task, a selected task has its right part starting no
later than \(l_i\), by the rule for the next task. A positive split
inside \([l_i,r_i-1]\) would make \(i\) boundary, and a completed
first child played before continuing with \(i\) still inner ends
before \(l_i\). Hence a right part that ends inside the interval
in this prefix must be from a down outcome. Its nonnegative discrepancy in the chosen cell can disappear as the slot increases, whereas any
negative contribution is constant on the interval. This proves
the first assertion, also when \(i\) stays inner.

The creating task and the first child of its split end before
\(u_i\). In the second child the boundary tasks are processed in
decreasing order of their ends. If one of them causes a split,
all the remaining old boundary tasks go to its first child,
which is played first and has the same left range. No inner
task intervenes while an old boundary task remains. This proves
the second assertion.
\end{proof}

Put \(H_0=a+\delta\). The next proof separates the two sources of
positive discrepancy at a slot. The first is a group with the same
beginning of its right parts. The second consists of earlier tasks
whose right parts can end inside the current interval.

\begin{lemma}\label{damage}
On every play, at every slot of every cell, the surviving small
tasks have total discretized demand at most \(K+4H_0\).
\end{lemma}
\begin{proof}
\par\smallskip\noindent\textbf{Claim 1: the prefix before the creating task.}\enspace Consider a surviving down task \(i\) in the cell.
The retained discrepancy of \(B_i\) at \(r_i\) is less than \(a\).
Otherwise, by the first part of Lemma~\ref{order}, its retained
discrepancy would be at least \(a\) everywhere on \([l_i,r_i]\).
The undeleted prefix would then witness badness at every slot,
so the first deletion test would have removed \(i\).

\par\smallskip\noindent\textbf{Claim 2: the intervening boundary tasks.}\enspace The retained discrepancy on \(P_i\) from tasks strictly before
\(i\) and outside \(B_i\) is at most \(H_0\). For an inner task the
sum is zero. For a boundary task, by Lemma~\ref{order} all
nonzero contributions are constant on \(P_i\). If there is a
surviving down task of this group in the cell, take the earliest
one, say \(k\). Prior retained contributions in this group are
nonpositive. Task \(k\) contributes at most \(\delta\). The rest
up to but excluding \(i\) contributes less than \(a\) at
\(u_k=u_i\) by the second deletion test for \(k\). The same bound
holds throughout \(P_i\) by the order property. If there is no
such \(k\), the sum is nonpositive. We have proved in particular
that for any surviving down task \(i\),
\begin{equation}\label{atend}
 \text{retained discrepancy strictly before \(i\) at \(r_i\)}
                \ \le\ a+H_0 .
\end{equation}

\par\smallskip\noindent\textbf{Claim 3: the discrepancy at an arbitrary slot.}\enspace Fix now a slot \(t\). If there is no surviving down task with
\(t\in P_i\), the retained discrepancy there is nonpositive.
Otherwise let \(i\) be the last such task. We bound the contribution
of \(B_i\) at \(t\). If none of its surviving down tasks in this cell
covers \(t\) on the right and ends before \(r_i\), its retained
discrepancy at \(t\) is at most that at \(r_i\), hence less than \(a\).
Indeed all negative contributions are constant across the interval.

In the remaining case let \(j\) have the smallest end among those
surviving down tasks of \(B_i\) with \(t\in P_j\) and \(r_j<r_i\).
On \([t,r_j]\) the retained discrepancy of \(B_i\) is constant.
No contributing down task disappears earlier, no new one can
start there, and all up contributions are constant. Evaluate this
prefix at \(r_j\). The part before \(j\) contributes at most \(a+H_0\)
by \eqref{atend} applied to \(j\). Task \(j\) contributes at most
\(\delta\), and the segment strictly after it up to the end of
\(B_i\) contributes less than \(a\) by its second deletion test at
\(r_j\). Thus the contribution from \(B_i\) at \(t\) is at most
\[
             (a+H_0)+\delta+a=a+2H_0 .
\]
The four contributions to retained discrepancy are the prefix, the intervening group, task \(i\), and later tasks. Their sum is bounded by
\[
 (a+2H_0)+H_0+\delta+0=4H_0 .
\]
Add at most \(H_0\) for the intervening boundary group and at most \(\delta\) for \(i\). Later retained contributions at \(t\) are
nonpositive by the choice of \(i\). The resulting bound is
\(a+3H_0+\delta=4H_0\). The surviving demand equals the surviving
charge plus this discrepancy. Lemma~\ref{geom} bounds the charge
by \(K\), as required.
\end{proof}

In particular \(K+4H_0\le1+12a\). The argument uses the order of
all selected tasks even when a split was caused by a different
cell. It does not assume that the sequence of tasks chosen by
the strategy is independent of the coins.

\section{Profit after deletion and deterministic extraction}\label{profit}
For a task selected after a favorable history, a large past
discrepancy can be very likely conditional on this selection.
It would therefore be incorrect to multiply its selection
probability by the unconditional bad-slot probability. We use
a fractional packing bound to control the first test, and
condition only on the past for the second test.

\subsection{A bound on the profit exposed to bad slots}
Use the following auxiliary program for all the small tasks of
the current width trial, regardless of the cells chosen in the game.
Let \(W\) be its optimum.
\[
 \max\sum_i p_i x_i,\qquad
 0\le x_i\le1,\qquad
 \sum_{i:\,t\in[l_i,r_i]}d_i x_i\le1\quad\text{for every slot }t.
\]
Use any optimal nonnegative dual variables \(\alpha_i\) for the
upper bounds and \(\lambda_t\) for the slot inequalities. Thus
\begin{equation}\label{dual}
  p_i\le\alpha_i+d_i\sum_{t=l_i}^{r_i}\lambda_t,\qquad
  \sum_i\alpha_i+\sum_t\lambda_t=W .
\end{equation}

\begin{lemma}\label{price}
For the unaugmented block optimum \(P\) we have \(W\le2P\).
\end{lemma}
\begin{proof}
Independently sample the small tasks with probabilities \(x_i\)
from an optimal fractional solution. Discard a sampled task if
the tentative discretized load at its start exceeds \(3\).
Conditional on its selection, the mean there is at most \(1+\delta\),
so by Markov's inequality its retention probability is at least
\(1-(1+\delta)/3\ge1/2\). For any slot take the latest start of
a retained task active there. Every retained task there contributed
to that start test, so the retained load is at most \(3\).

The true demands therefore have peak at most \(3w\). In a separate
slot add equal dummy tasks of total height \(3w\) and individual
height at most \(\rho(a)w\). The appendix guarantees a packing of
height \(3(1+a)w\le U\), since \(w\le aU\) and each real task has
height at most \(\beta w\). Remove the dummies and use the bottom
of the original strip. Every task has bottleneck at least \(U\).
This yields expected feasible profit at least \(W/2\), proving
the claim.
\end{proof}

For cell \(b\) and slot \(t\), let \(Z_{bt}\) be the indicator of
badness and \(A_{bt}\) the total discretized small demand selected
there before deletion. Define
\[
 Q_1=\sum_b\left(\sum_i\alpha_i Z_{b,l_i}
                     +\sum_t\lambda_t Z_{bt} A_{bt}\right),
\]
where the \(i\) sum runs over the small tasks. For any play this
dominates the loss of the first test. In fact for a deleted task
its start and every slot in \eqref{dual} are bad in its chosen
cell. At each slot the total associated demand is at most
\(A_{bt}\). By Cauchy--Schwarz and Lemma~\ref{tail},
\(\E[Z_{bt}A_{bt}]\le3\sqrt{\pi}\). Hence
\begin{equation}\label{p1}
       \E Q_1\le 3F\sqrt{\pi}\,W\le 6F\sqrt{\pi}\,P .
\end{equation}

Let \(Q_2\) charge \(p_i\) separately for each of the two second-test
events of every selected down task, allowing double counting.
Conditioning just after the down outcome fixes its cell, \(u_i\)
and \(r_i\). For each of these slots Lemma~\ref{tail} applies to
the subsequent play, even if the remaining policy depends on
this outcome. Summing the conditional bounds gives
\begin{equation}\label{p2}
                            \E Q_2\le2\pi G .
\end{equation}
Let \(Y\) be the profit of the play before deletions minus
\(Q_1+Q_2\). The actual profit after deletion is at least \(Y\) for
every play. Using \eqref{value}, \eqref{p1} and \eqref{p2},
\begin{equation}\label{gain}
       \E Y\ge(1-2\pi)(1-\pi)(1-2\gamma)P-6F\sqrt{\pi}\,P .
\end{equation}

\subsection{Computing conditional expectations}
We give details because the strategy is adaptive and the sequence
of splits is random. We use the deterministic maximizing policy
from the game table. Its execution is a sequence of recorded
selections. A split concatenates the two subplays in the prescribed
order, with independent fresh coins after their starting states
are fixed. A down or up event includes its cell, right part and
outcome. An omission has no increment.

For a fixed cell and slot, a sequence has a summary \((S,M,A)\)
consisting of total discrepancy, maximum prefix discrepancy
(including zero) and total selected small demand at that slot.
For two successive sequences the combination rule is
\[
 (S_1,M_1,A_1)\circ(S_2,M_2,A_2)
 =(S_1+S_2,\ \max(M_1,S_1+M_2),\ A_1+A_2).
\]
For example, consider discrepancy increments \(2z,-3z\) with selected demands totaling \(5z\), followed by increments \(4z,-z\) with total demand \(6z\). Their summaries are \((-z,2z,5z)\) and \((3z,4z,6z)\). The concatenated result is \((2z,3z,11z)\), as can also be checked directly from the four prefix sums. Thus one can tabulate the distribution of this summary in every state. Use point masses for single records, multiply probabilities
and combine summaries for concatenation, and mix the two successor
distributions with their coin probabilities. The game table is
acyclic. The summary gives both \(\E Z_{bt}\) and
\(\E[Z_{bt}A_{bt}]\). Summing these expectations suffices for \(Q_1\).

For \(Q_2\) do a separate calculation for each task \(i\), choice of
cell, choice of endpoint test and possible tested slot. Mark the
record if \(i\) is selected down in this cell with this tested slot.
There is at most one mark. In addition to the whole-sequence
summary, keep a flag and, if marked, the discrepancy sum and
maximum prefix of the suffix strictly after the mark. When the
first sequence contains the mark, append the second sequence to
that suffix by the same combination rule. If only the second
sequence contains the mark, take its own suffix. The probability
of a mark and suffix maximum at least \(a\) gives the contribution
after multiplication by \(p_i\). The two endpoint tests are
calculated separately, even if \(u_i=r_i\). In particular,
\(u_i\) is taken from the realized record. It need not equal
\(l_i\) and need not be known before computing the policy. Expected unpenalized profit is additive.

After actual choices have been fixed through some point in a play,
the remaining computation consists of the current continuation
followed by pending second children at earlier splits. Their states
are fixed. Concatenate their distributions with the point mass
of the prefix already played. For each next coin compare the two
conditional expectations of \(Y\), taking a positive-probability
outcome with the larger expectation. Their weighted average is
the old expectation. Induction therefore gives a deterministic
play with \(Y\ge\E Y\). The numbers of summaries and the bit sizes
of their probabilities are bounded in Section~\ref{finish}.

\section{Approximation guarantee and running time}\label{finish}

\begin{proof}[Proof of Theorem~\ref{main}]
We first bound the number of cells. Since \(p=32D\) in the
appendix, \(\beta=\rho(a)/4\) and \(B_w\le 2\cdot10^{15}D^6\lceil\log_2(64D)\rceil\le10^{26}D^9\). At the smallest width,
\[
 F\le (1+5a)D^T B_w^{T-1}\le 2D^T B_w^{T-1},
 \qquad \ln F\le T(64+10\ln D).
\]
In particular \(6F\sqrt{\pi}\le a\). Indeed, using \(\ln D\le D/16\)
for \(D\ge128\), and \(T\le D\), we have
\[
 \ln(6\sqrt 2 D)+D(64+10\ln D)
 \le 65D+10D^2/16\le D^3/16 .
\]
Exponentiating and using \(\sqrt{\pi}=\sqrt 2\exp(-D^3/16)\)
proves the assertion. This also implies \(3\pi\le a\).

\paragraph{Profit.}
Fix an optimal packing for the original instance. In each block
let \(P\) be the optimum for that block alone. It is at least
the profit contributed there by this fixed packing. For the width given by
Lemma~\ref{grid}, the deterministic play achieves profit after
deletion at least \(\E Y\). By~\eqref{gain} this is at least
\((1-3\pi-2\gamma-6F\sqrt{\pi})P\ge(1-4\gamma)P\).
Every task is omitted by exactly one residue trial at the
class separation step. Thus one trial retains at least
\((1-\gamma)\OPT\) before the width choices. The algorithm takes the
best trial, giving at least
\[
 (1-\gamma)(1-4\gamma)\OPT\ge (1-5\gamma)\OPT\ge\OPT/(1+\varepsilon),
\]
where \(5\gamma\le\varepsilon/(1+\varepsilon)\).

\paragraph{Addresses.}
By Lemma~\ref{damage} the surviving small tasks have load at most
\([K+4(a+\delta)]w\le(1+12a)w\) per cell. At a new slot outside
all lifetimes, add simultaneous dummy tasks of total height
\((1+12a)w\), split into equal parts of height at most \(\rho(a)w\).
The maximum height, including the original small tasks, is at most
\(\rho(a)\) times the new peak. Appendix~\ref{sec:box} therefore
gives a packing in height \((1+a)(1+12a)w\). Remove the dummies.
By Lemma~\ref{geom} no surviving small task in a cell meets an
explicit reservation there in time. Consequently the dilated
cells give a feasible placement. Its top for task \(i\) is at most
\[
 (1+5a)(1+a)(1+12a)b_i
 =(1+18a+77a^2+60a^3)b_i\le(1+20a)b_i .
\]
For a block beginning at \(U\), the next lower block ends at \(U/D\)
and subsequent endpoints decrease by factors of \(D^T\).
The total translation is at most
\((1+20a)(U/D)/(1-D^{-T})\le2aU\). The translated blocks are
disjoint in address space since each uses at most \((1+20a)V\)
before translation. As \(U\le b_i\), the final top is at most
\((1+22a)b_i\le(1+\eta)u_e\) on every edge used by \(i\).

\paragraph{Number of states.}
Write \(J=1+K/g=O(FD^6)\). Each of the two budget functions per cell has at most \(J\) pieces by Lemma~\ref{inv}. This holds even on the left range, where the finer mesh is used: that range initially has at most \(J\) pieces and each update followed by a suffix minimum creates no new breakpoint. Each piece has
\(O(n)\) possible endpoints and at most \(1+K/z=O(nFD^6)\) values.
There are two further prefix endpoints per cell and four indices
for the ranges and cutoff. The functions \(q\) have the same piece
bound by monotonicity on the coarse mesh. Trying all divisions,
cells and placements thus takes at most
\[
                    (nFD)^{O(F^2D^6)}
\]
table operations, including the state enumeration. One can
generate only the reachable states recursively and store their
values. In particular no test of reachability of a proposed
budget function is needed.

\paragraph{Bit complexity and extraction.}
A common denominator for the coin probabilities is \(\Delta=\delta/z=8FnD\): every \(d_i\) is an integral multiple of \(z\). A play in a state with \(m\) remaining tasks uses at most
\(m\) coins. All probabilities in the summary tables have
denominators dividing \(\Delta^m\), since two children have disjoint
task sets. For expected profits multiply this common denominator
by the product of the input profit denominators. Maximizing over
rational values preserves this bound. Each coordinate of a summary
is a multiple of \(z\) of absolute value at most \(nK\), so each
table for a fixed test has polynomial size in \(n,F,D\). Each
concatenation uses a product of two such tables with a constant
number of coordinates. There are \(O(Fn^2)\) tests, at most \(n\)
actual coin decisions and at most \(n\) pending subplays per
decision. Conditioning on a fixed prefix uses the unchanged
probabilities of future coins. These computations therefore cost
only another polynomial factor per state. The rational linear
program and its dual have polynomial size and can be solved in
polynomial bit time~\cite{kh}.

Bottlenecks and class indices can be computed by rational
comparisons with integer powers of \(D\), using reciprocals for
negative indices. The absolute class indices of positive input
bottlenecks are \(O(\LL+1)\). Only nonempty blocks are stored,
at most \(n\) per trial. All grid and translation data have bit
length polynomial in \(\LL,n,D,\log F\). Dummy multiplicities and
the work of the appendix are polynomial in \(D\) and the instance
length per cell. Combining these bounds, including the \(T\)
residues and \(T\) width choices and using \(F\le D^{O(T)}\), we obtain \(\LL^{O(1)}n^{D^{O(T)}}\) bit operations. Indeed for \(n\ge2\), \(\log(nFD)=O(\log n\,(1+\log(FD)))\). The extra factor \(1+\log(FD)\), together with \(F^2D^6\), is bounded by \(D^{O(T)}\).
\end{proof}

\section{A fixed number of identical copies}\label{copies}

\begin{corollary}
Consider \(r\ge1\) identical copies of the path. Each task may be
selected on at most one copy and must keep its address and copy.
Theorem~\ref{main} holds for this variant in time
\(\LL^{O(1)}n^{(\max\{D,r\})^{O(T)}}\), polynomial for fixed
\(r,\varepsilon,\eta\).
\end{corollary}
\begin{proof}
Use \(D'=\max(D,r)\) in place of \(D\) throughout, retain \(T\),
and use \(r\) copies of the cells in a block. All shifts can be
shared by summing comparison profits over the copies. Each
selection now specifies one copy and its cells. Use the total
number of cells in \(g\), since one split affects all copies.
The bound on \(\ln F\) increases by at most \(\ln r\) beyond the
single-copy estimate at \(D'\), which is absorbed by replacing
\(64\) with \(65\) in the concentration calculation. The auxiliary
fractional program is unchanged since its sampled tasks can
all be packed on one copy in the proof of Lemma~\ref{price}.
The order and the deletion proof apply to each cell separately.
This gives time \(\LL^{O(1)}n^{(D')^{O(T)}}\).
\end{proof}

\section{Uniform capacity without augmentation}\label{choices}

We now prove Theorem~\ref{uniform}. Recall that the capacity is normalized to one.
For clarity, the accuracy parameters for the uniform proof are denoted by \(D_u,a_u\) in the running-time statement. Within Sections~\ref{choices}--\ref{runtime} we use the shorter \(D=D_u,a=a_u\); all cell widths, capacity blocks, and meshes in these sections are local to this proof. Each invocation of Theorem~\ref{main} sets its
own parameters using the two accuracies passed to that call.

For each of the demand-threshold trials defined below, the algorithm constructs four feasible solutions.
\begin{enumerate}
\item Use the augmented scheme at a reduced capacity to pack medium and small tasks inside the original strip. Compute such a solution also for every consecutive range of slots.
\item Construct a layered graph representing the possible positions of all large tasks. Use the recursion in Section~\ref{jam} to insert small tasks below the large tasks.
\item Construct a second layered graph representing disjoint tall tasks and the precomputed solutions in the gaps between them. Place the tall tasks at the ceiling and use the same recursion to insert small tasks below them.
\item In the second graph allow several possible positions for each tall task. Apply the dynamic program of Sections~\ref{graph}--\ref{analysis} to insert small tasks on both sides of the tall tasks.
\end{enumerate}
Return the best solution over the four constructions and all trials. In the approximation analysis we compare their profits with five disjoint groups of an optimal solution. The grouping is not computed by the algorithm. Its five profit classes are \(H\) (tall), \(M\) (medium), \(I\) (small and not meeting a tall task), \(J\) (relatively large small tasks meeting a tall task), and \(S\) (tiny tasks meeting a tall task). The following table previews the guarantees, omitting accuracy losses. The precise classes and the proof of these guarantees follow below.
\[
\begin{array}{c|ccccc}
 &H&M&I&J&S\\\hline
\text{Cut}&0&1/2&1&1&1\\
\text{All large tasks}&1&1&0&1/2&0\\
\text{One side}&1&1/2&1&1/2&0\\
\text{Both sides}&1&1/2&1&0&1
\end{array}
\]
The first three constructions are proved independently of the fourth. The final combination weights these rows by \(2/3,1/3,1/3,1/3\), respectively. This explains the target \(5/3\) before the technical details.

\subsection{Trials and comparison classes}
Set \(D=\lceil10^4/\varepsilon\rceil\) and \(a=1/D\). Use the
threshold \(\rho(a)\) from Appendix~\ref{sec:box}, so that
maximum demand at most \(\rho(a)\) times the peak load permits
packing in height \((1+a)\) times that load. Put
\[
  \delta=a^5,\qquad \beta=\min\{\delta/4,\rho(a)/4\},\qquad
  \tau=\beta aD^{-(D-1)} .
\]
Remove individually infeasible and zero-profit tasks. Try \(D\)
values of \(d\), starting with \(d=a\) and using
\[
          r=ad/64,\quad z_0=ad/4,\quad
          \mu=a^{14}d,\qquad d_{\rm next}=\mu .
\]
In this trial discard demands in \((\mu,d]\) and tasks with
\(r<1-h_i<2d\). The first intervals are disjoint across trials.
The second intervals are disjoint as well, since \(2\mu<r\).
Hence one trial loses at most \(2a\OPT\) from a fixed optimum.
Use the remaining packing for comparison. In particular
\(\mu\le ad/4\) and \(\mu\le a^{15}\le\rho(a)/4\) by
\(D\ge10^4\) and the conservative weaker bound \(\rho(a)\ge a^8/(2\cdot10^{13}\cdot32^7)\), as shown in the appendix.

Call tasks with \(h_i\ge1-r\) tall, those with \(d<h_i\le1-2d\)
medium and those with \(h_i\le\mu\) small. The tall and medium
tasks together are called large. Use distinct event slots as
in Section~\ref{alg}, introducing tasks one at a time before any
removals on each original edge. Use inclusive intervals from
introduction to removal. This preserves all pairwise intersections.
Any construction on the event intervals gives a packing for
the original path. In particular a pair sharing an original
edge has a common event slot, since all introductions on that edge
precede all removals there.
The graph constructions below use these refined intervals.

In the comparison let \(H,M\) denote the profits of tall and
medium tasks. The tall tasks are disjoint in time. A medium
task cannot meet a tall task since \(d>r\). Write \(I\) for the
profit of small tasks meeting no comparison tall task. For
each remaining small task define
\[
               b_i=\min_{j\text{ tall in the comparison}:\,
                             I_j\cap I_i\ne\varnothing}(1-h_j).
\]
We have \(b_i\ge h_i>0\). Denote by \(J\) the profit of these
tasks with \(h_i>\tau b_i\) and by \(S\) that of those with
\(h_i\le\tau b_i\). Every task counted by \(J\) or \(S\) lies
entirely in \([0,r)\) or entirely in \([1-r,1)\) because it meets
a tall task. It stays on that side throughout its interval.
In summary
\[
                       H+M+I+J+S\ge(1-2a)\OPT .
\]
The algorithm need not identify the comparison or its classes.

\begin{figure}[htbp]
\centering\setlength{\unitlength}{0.8mm}
\begin{picture}(142,61)
\put(5,4){\framebox(132,50){}}
\put(5,12){\line(1,0){132}}\put(5,46){\line(1,0){132}}
\put(51,11){\framebox(36,36){tall task}}
\put(13,17){\framebox(32,23){gap packing}}
\put(94,17){\framebox(34,23){gap packing}}
\put(43,48){\rule{48\unitlength}{3\unitlength}}
\put(60,6){\rule{43\unitlength}{3\unitlength}}
\put(0,4){\makebox(0,2){\(0\)}}\put(0,54){\makebox(0,2){\(1\)}}
\put(0,12){\makebox(0,2){\(r\)}}\put(0,46){\makebox(0,2){\(1-r\)}}
\put(53,57){\makebox(35,3){upper-side task}}
\put(60,0){\makebox(43,3){lower-side task}}
\end{picture}
\caption{Tall tasks separate gaps; any small task meeting a tall task is confined to one outer band. The central interval is available for the stored gap packings. Heights are schematic.}\label{fig:uniform}
\end{figure}

\subsection{The cut and the values for time intervals}
On any consecutive range of slots call Theorem~\ref{main}
on the medium and small tasks wholly contained there. Use capacity
\(1-z_0\), augmentation \(z_0/2\) and profit accuracy \(a\). The output
fits in the central interval \([r,1-r)\) after translation, since
\((1-z_0)(1+z_0/2)\le1-2r\).

For a comparison containing only these tasks, choose either
of the outer bands of width \(d\) with equal probability.
Choose the start of a strip of height \(z_0\) uniformly among
the positions keeping it within the chosen band. Remove all
tasks intersecting it in positive length and close the gap
by translation. Each small task is removed with probability at
most \((\mu+z_0)/(d-z_0)\le a\). Each medium task touches at most
one band in positive length, since its height is at most \(1-2d\).
Thus its probability of removal is at most \(1/2\). Averaging
gives a comparison of height \(1-z_0\). The call on the whole
path therefore gives profit at least
\begin{equation}\label{cut}
                    (1-2a)(M/2+I+J+S).
\end{equation}
Store the results of the calls on all ranges. In particular the
sum of the stored values for the gaps between consecutive
comparison tall tasks, including the end gaps, is at least
\((1-2a)(M/2+I)\). Indeed all the tasks counted by \(M\) or \(I\)
are wholly inside these gaps. Empty gaps have value zero.

\subsection{Two graphs}
A path in either graph below specifies a sequence of choices
with additive rewards. There is one transition per slot.
A transition at a slot of a chosen tall task is marked. In all
uses of the graphs an additional small task can earn reward
only if it meets at least one mark.

\paragraph{The graph for all large tasks.}
A vertex records the large tasks active just after the preceding
event and their addresses. Allow all nonnegative bottoms equal
to one minus a sum of at most \(\lceil1/d\rceil\) large demands,
requiring feasibility. At introduction we may insert the task
in a legal position for its profit, or omit it. At removal delete
it if present. At other events do nothing. Use empty initial
and final sets. During each event use the active set including
any task introduced or about to leave. The label \(c_t\) is the
lowest active large bottom, or one if the set is empty.
An additional task must fit in \([0,c_t)\) throughout its interval.

\paragraph{The graph for tall tasks and gaps.}
From any time boundary permit a transition over a whole tall
task starting there, for its profit, or over any nonempty range
starting there, for its stored central packing value. Expand
each such transition to a dedicated path of single slots, with
reward only on its first step and no internal entry or exit.
Only tall chains are marked. The resulting paths partition
time. An extra task meeting a mark cannot have been selected
by any of the chosen gap packings, since those use only tasks
wholly contained in their respective ranges. For the one-sided
use put each tall task at the ceiling and use \(c_t=1-h_j\) on
its chain and \(c_t=r\) in gaps. For the two-sided use we describe
the possible positions in Section~\ref{graph}.

\subsection{The three additional calls}
In the first two calls use the algorithm of Section~\ref{jam}
for tasks large relative to the free space. In both comparisons
take the more profitable side among the tasks counted by \(J\),
reflecting the original packing if necessary to put it at
the bottom. Its profit is at least \(J/2\).

In the graph for all large tasks move every comparison large
task upwards as far as possible in its original vertical order
on overlaps. Process by decreasing original bottom and put each
task immediately below its lowest already placed neighbor, or
at the ceiling if there is none. This never lowers a task.
Following tight contacts upwards gives at most \(\lceil1/d\rceil\)
terms in each sum defining a bottom. The chosen small tasks
remain feasible below all these large tasks since their bottoms
are less than \(r<d\) and no large task can have been below them
on an overlap. At a marked slot on a tall task \(j\) the free
height is \(1-h_j\). We obtain
\begin{equation}\label{all}
                        H+M+(1-a)J/2 .
\end{equation}
In the one-sided graph for tall tasks and gaps, the same small
tasks fit under \(c_t\) because their tops are at most \(r\).
Using the comparison tall tasks and the stored solutions for
the gaps gives
\begin{equation}\label{one}
                  H+(1-2a)(M/2+I)+(1-a)J/2 .
\end{equation}
Finally the two-sided game in Sections~\ref{graph}--\ref{analysis}
gives
\begin{equation}\label{profile}
             H+(1-2a)(M/2+I)+(1-150a)S-4a\OPT .
\end{equation}

\paragraph{Combining the choices.}
Let \(Z\) be the best profit over all trials and calls. Give
weight \(2/3\) to~\eqref{cut} and weight \(1/3\) to each of
\eqref{all}, \eqref{one} and \eqref{profile}. Before errors
the coefficients of \(H,M,J,S\) are each one. For example \(M\)
receives \(1/3+1/3+1/6+1/6\) and \(J\) receives
\(2/3+1/6+1/6\). The coefficient of \(I\) is \(4/3\).
More explicitly, ignoring errors for the moment, the contributions
are as follows.
\[
\begin{array}{c|c|ccccc}
\text{bound}&\text{weight}&H&M&I&J&S\\ \hline
\eqref{cut}     &2/3&0&1/2&1&1&1\\
\eqref{all}     &1/3&1&1&0&1/2&0\\
\eqref{one}     &1/3&1&1/2&1&1/2&0\\
\eqref{profile} &1/3&1&1/2&1&0&1\\ \hline
\text{weighted sum}&5/3&1&1&4/3&1&1
\end{array}
\]
Each row before weighting has an error of at most
\(2a\OPT\), \(a\OPT\), \(3a\OPT\) and \(156a\OPT\), respectively.
The weighted sum of these errors is at most
\((4+1+3+156)a\OPT/3<60a\OPT\). The left weights sum to \(5/3\), so
\[
              (5/3) Z\ge(1-62a)\OPT .
\]
Since \(62a(5/3+\varepsilon)\le\varepsilon\), these four
inequalities suffice for Theorem~\ref{uniform}.

\section{Dynamic programming for relatively large tasks}\label{jam}

We prove the guarantees used in~\eqref{all} and~\eqref{one}.
The input is one of the two one-sided graphs, with labels \(c_t\)
and marks as above. Fix a comparison path and a feasible set
of additional small tasks below its labels. Suppose each such
task has a marked witness \(t\in I_i\) with \(h_i>\tau c_t\).
Both comparisons have this property by choosing a tall task
attaining \(b_i\). We retain the path reward and at least \(1-a\)
of this additional profit in the comparison bound. The algorithm
may output a different path.

\paragraph{The finite address set.}
We use the bounded-level statement of M\"omke and
Wiese~\cite[Lemma 45 and its proof in Section 8.1, arXiv:1911.10871v1]{mw},
based on their earlier work~\cite{mw15}, for
an instance with fixed capacities \(c_t\) in which every task
has demand greater than \(\tau\) times its bottleneck. This applies
to the comparison small tasks themselves because their witness
gives the required inequality. An anchor is a distinguished height used to define possible task tops. In integer units, losing at most an \(a\) fraction of their profit, one can assume every remaining top is either an anchor or is obtained from an anchor by
subtracting at most \(q=q(a,\tau)\) task demands. Here \(q\) is a
constant for fixed parameters. The anchors are capacity values and powers of \(1+\tau\) from one to the maximum capacity in integer units. The level of a task is the number of steps needed to reach its top from an anchor along contacts with tasks above it (a task with top on an anchor has level one). This is the only bounded-level structural result for relatively large tasks that we invoke. It changes no capacity or task interval, so
the retained tasks still have their witnesses.

To justify the integer reduction, first clear the denominators
of all demands, the common capacity and \(r\) by one common
multiple. Every possible one-sided graph label is now integral.
The comparison addresses need not have been integral. Rounding
each bottom down preserves feasibility since, for an integer
height \(h\), \(x+h\le y\) implies
\(\lfloor x\rfloor+h\le\lfloor y\rfloor\). Apply the
fixed-profile result to just the comparison tasks with witnesses.
All of them fit before this application, so the optimum on this
restricted instance is their total profit. The profile used for
this existence argument is never given to the algorithm.
Use the union of possible capacity values from the entire
graph. A power used as the top of a task \(i\) must be between
\(h_i\) and \(h_i/\tau\) in the same units, since its marked witness
still limits its top. Thus only \(O_\tau(1)\) powers per possible
anchor task are needed. Their exponents can be found by
comparisons with integer powers of rationals. Form all the
stated differences and subtract one further demand to get the
list of bottoms. Discard values outside the strip and return
to normalized units. This list contains the comparison addresses
and is polynomial for fixed parameters. On slots with label zero
no comparison small task is active. Such slots can equivalently
be omitted by applying the fixed-capacity lemma separately on
each positive component.

\paragraph{State and invariant.}
Let \(B=\lceil1/\tau^2\rceil+1\). A state specifies a consecutive
range \(Q\), graph end vertices, a floor \(f\) from the bottom list
or zero, and at most \(2B\) inherited tasks with their addresses.
Each inherited task reaches into \(Q\) from outside and has top
greater than \(f\). Require that the graph labels be at least
\(f\) throughout \(Q\) and cover every inherited top where active.
New tasks must be wholly contained in \(Q\), have bottom at
least \(f\), and avoid all inherited tasks. The state value counts
only graph rewards within \(Q\) and profits of new tasks.
The range is bounded by the layer immediately before its first
slot and the layer after its last slot. Every restriction to a
subrange keeps the full task identities and addresses, and
clips only the slots on which inherited tops are tested.
The root uses the entire range, floor zero and empty list.
An empty range requires matching vertices. One option in every
state is to choose no new task and take a longest feasible
graph path with the stated label constraints. A state with no
such path is infeasible. We discard it rather than assigning
it the value zero.

\paragraph{Raising the floor.}
For a nonempty new set guess a minimum-bottom task \(i\),
its bottom \(y\ge f\) and a marked witness \(t\in I_i\).
Guess the transition at \(t\), enforcing \(h_i>\tau c_t\).
In the comparison take the maximal interval \(Q'\subseteq Q\)
containing \(t\) on which the labels are at least \(y\).
Guess this interval and its end vertices. It must contain \(I_i\).
At each immediate neighbor of \(Q'\) inside \(Q\), guess a
transition with label below \(y\) satisfying the old floor and
inherited requirements. The portions strictly beyond these
neighbors are independent calls with the old floor and
restricted inherited lists. No new task of bottom at least
\(y\) could cross either neighbor, so the comparison is among
these choices. In these exterior calls we may keep floor \(f\)
since they have no contact with the new tasks in \(Q'\).

This step is useful even though \(y\) is a bottom of a small
task. A task whose top is at most \(y\) can be forgotten on
\(Q'\) only because the label lower bound \(y\) is imposed there.
Without that lower bound a later choice of the large rectangles
could intersect a forgotten task.

\paragraph{Splitting at the witness.}
Guess the new tasks covering \(t\), including \(i\), and their
bottoms, all at least \(y\). Enforce containment in \(Q'\),
pairwise compatibility, and compatibility on all overlaps
with the old list. Check the transition at \(t\) against all
active tops. Of the old tasks covering \(t\), keep for the count
those with top greater than \(y\). Together with the new tasks
covering \(t\) there may be at most \(B\) of them. All newly
selected tasks here meet the marked transition, even if it is
not their own witness.

To see why the count suffices in the comparison, each of
these tasks other than \(i\) must lie above \(i\) at \(t\), by
disjointness and the definition of the count. Its top is
at least \(h_i>\tau c_t\). Its demand is greater than \(\tau\)
times its own witness capacity, which is at least its top.
Thus its demand exceeds \(\tau^2c_t\). Fewer than \(1/\tau^2\) such tasks fit above \(i\), plus \(i\) itself, proving the bound.

Recurse independently strictly to the left and right of \(t\)
inside \(Q'\) with floor \(y\). Pass all inherited and newly
guessed tasks meeting that child whose tops exceed \(y\).
Use the matching graph vertices at the cuts. At the new
boundary at most \(B\) tasks enter by the count. At the other
boundary only an old list from that side can enter without
covering \(t\). Inductively at most \(B\) inherited tasks enter
from each side, assigning a task spanning the range to just
one of the two lists. On an exterior call keep the old list
assignment. Inside \(Q'\) put the tasks covering \(t\) on the
list for that new boundary. More precisely, every old task
meeting the left child but not \(t\) came through the left
boundary of \(Q\), and every task meeting the left child from
the right covers \(t\). The right child is symmetric. Hence
\(2B\) entries suffice.

Maximize the sum of child values, guessed transition rewards
and profits of the new tasks at \(t\). Every recursion shortens
the range. Forgotten inherited tasks are below the new floor,
and all other overlaps with prior choices remain tested.
A newly selected task covers a removed slot, so it cannot be
selected again. It need only meet a mark in the output.
The relative-size witness for every task is a property of the
comparison that bounds how many guesses are needed. Requiring
each guessed task to satisfy the relative-size inequality at the
pivot of another task would not be justified. Induction proves soundness, and the guesses
just described realize the discretized comparison. This proves
both one-sided bounds.

\section{Choosing the two free heights}\label{graph}
\subsection{Positions of tall tasks}
Use the graph for tall tasks and gaps. On a tall chain for
task \(j\) write \(c=1-h_j\), and on a gap chain write \(c=2r\).
The two available heights are measured from the floor and
ceiling respectively. On a gap they are \(r,r\). On a tall chain
of positive free height offer every split \((v,c-v)\) with \(v\)
a multiple of \(ac\) and both parts at least \(20ac\).
Choose it once by using a separate dedicated path for each split.
A zero free height gives only \((0,0)\). The selected tall task
has bottom \(v\). Each transition thus carries the total \(c\),
the two heights and a mark bit.

There is a choice following the comparison tall tasks with
the following property. For an original side of height \(x\)
at a tall task, the new height is at least
\((1-80a)x+39ac\). Indeed choose the lower height by rounding
\((1-80a)x+40ac\) down to a multiple of \(ac\), giving the
rounding difference to the upper side. The two unrounded
targets sum to \(c\). The same lower bound holds in a gap
for \(x=r\). The small tasks counted by \(S\) keep their original
side. On each slot let \(x\) denote its original available height
on that side, taking \(r\) in a gap. The original top measured
from that side is at most \(x\).

\subsection{The hierarchy of subproblems}
Use the class intervals \([D^j,D^{j+1})\) for all relevant
integer \(j\). For each of \(D\) residue trials skip one class
index modulo \(D\) for small tasks. Each block of the remaining
\(D-1\) classes has lower endpoint \(U\) and upper endpoint
\(V=D^{D-1}U\). The following block begins at \(DV\). Use the
finite list of consecutive blocks from the first one needed
for the smallest positive total \(c\) through the last one with
\(U\le1\). Include intervening empty blocks. A zero total never
supports a small task.

For each block and each interval of slots, specify the two
graph vertices at its ends and require \(c\ge U\) throughout.
A table entry stores a feasible solution with exactly these
end vertices. Fill the tables from the highest block to the
lowest. Within an entry use the following graph.
\begin{itemize}
\item Allow single transitions of total at least \(U\), with
their original reward and heights.
\item For any subinterval one may use a computed entry of the
next higher block in place of its transitions. The end vertices
must agree. Expand this choice into a dedicated path of transitions
of the same duration, and pay the whole stored reward once.
On this chain report both available heights as \(V\) for local
tests, and report no marked slot of total below \(V\).
\end{itemize}
The reports are safe since the true total there is at least
\(DV\) and each side has at least \(20a\) of it, hence at least
\(V\). At the outermost level take a longest path allowing all
original transitions and any disjoint entries of the lowest block,
with the same convention for rewards. This permits zeros and
skipped low labels. Adjacent entries are allowed. Expansion of
all selected chains is the reconstruction. A dedicated path
may cross table boundaries, but its internal vertices uniquely
determine its continuation.

\paragraph{What a stored value represents.}
A block entry between two original graph vertices is a path
fragment. Its value counts the rewards of the original
transitions inside the fragment, plus the profits of small
tasks allocated by this entry and its descendants. It does
not charge again for a chain already in progress at the
initial vertex. If the fragment ends inside a chain, the
promised continuation is enforced by that vertex. Only the
full path must have all chains completed. Each use of a
higher entry introduces fresh internal vertices for its
compressed representation. On expanding it, the two original
boundary vertices remain unchanged. Consequently each
original transition is paid at one slot of the expanded path.

\subsection{Choices made in one table entry}
Put \(w=aU\) and \(F=2V/w=2D^D\). On each side use cells indexed by
\(k=0,\ldots,F/2-1\) of width \(w\). The actual cell occupies
\[
 [2aU+(1+16a)kw,\ 2aU+(1+16a)(k+1)w)
\]
in distance measured from that side, using reflection for
the upper side. Only small tasks contained in the entry and
of demand at most \(\beta w\) are candidates. The candidate list is independent of the graph path.
In particular we do not filter the tasks by a guessed future
bottleneck. A task may choose
cell \(k\) on a side when
\begin{enumerate}
\item its actual cell top is at most \(V\) and the available
height on that side is at least this top on every slot of the
task, and
\item some slot of the task is marked and has total strictly
below \(V\).
\end{enumerate}
Thus each selected task meets a tall task and has a true minimum
total in \([U,V)\), since gap totals exceed every tall total.
It cannot occur again inside a chosen higher entry or a gap
packing. Two different entries of one block in the expansion
are disjoint in time. In particular all rewards are counted
only once.

To check uniqueness also across levels, suppose a task
chosen at this entry were chosen again at a higher one.
The latter requires that its entire interval be contained
in a substituted range of total at least \(DV\). Yet the former
requires a marked slot of total less than \(V\) on that very
interval. The mark is on an original transition and persists
on expansion, which is impossible for a duplicate.
The same mark excludes selection in any central gap packing.
For example, even if a small task has both endpoints inside
two different gap chains, a marked slot between them prevents
either gap from containing its entire lifetime.
This argument applies even to a chain crossing a table boundary.

\paragraph{Vertical separation.}
A lower block with upper endpoint \(V'\) uses cells whose actual
tops do not exceed \(V'\). For the block starting at \(U\), all
lower blocks have \(V'\le U/D=aU\), so they fit below its first
cell on each side. The two sides are disjoint by their available
height tests. Reservations on a gap stay outside its central
packing.

\paragraph{Additional space for certain tasks.}
For a positive capacity \(x\), let \(W(x)\) be the optimum of the
fractional interval packing problem over \emph{all} small tasks
in the trial, with variables in \([0,1]\), profits \(p_i\), true
demands \(h_i\) and load at most \(x\) at every slot. For each
block fix one optimizer \(y\) for \(W(aw)\) and call a task
protected in that block if \(y_i\ge1/2\). This designation is
the same in all entries of that block. The entire protected
family has load at most \(2aw\) at each slot.

Play the small-task game of Sections~\ref{alg}--\ref{profit} in the
entry, with the path choices described below. Keep all protected
tasks selected in the play. Apply the two deletion tests of
Section~\ref{algorithmrepair} only to unprotected down outcomes. Equivalently,
perform the usual deletions and restore the protected tasks.
Keep the full discrepancy sequence for both tests. Use the
dual prices of the local fractional problem on unprotected
candidates only in the first deletion estimate. Include all
selected tasks in the measured load at a bad slot. Deterministic
extraction and the packing inside each cell are justified in
Section~\ref{analysis}.

\section{Incorporating a path into the game}\label{word}
We explain the modification to the game in detail. It avoids
enumerating all residual profiles. The graph can have many
distinct labels. For this entry replace a label by the vector
of its answers to the \(F\) threshold tests and the test for
a mark of total below \(V\). These vectors take at most
\(2(F/2+1)^2\) distinct values by monotonicity on each side. Call such a value
a threshold vector. The summary of a sequence of threshold vectors records the
first and last slot of each threshold vector, using an absence symbol when
necessary. In a concatenation the first occurrence is the
earlier nonabsent first occurrence and the last is the later
nonabsent last occurrence.

\paragraph{Game rules recalled.}
The numerical parameters of Section~\ref{alg} are \(K=1+4a\),
\(g=a\delta/(8F)\) and \(z=g/n\). True demands in units of \(w\)
are rounded up to multiples \(d_i\) of \(z\). A cell starts with
budget \(K\). With ranges \(L=[s,b-1]\) and \(R=[b,c]\), first
consider a task crossing from \(L\) into \(R\) with greatest end
among the remaining boundary tasks. If none exists, take the
earliest starting remaining inner task. A boundary task uses
a suffix of \(L\) and a prefix of \(R\). For an inner task forget
the unused positions before its start so that it too uses a
prefix on the right. After the budget tests a selected task
pays \(d_i\) on the left. On the right it pays \(\delta\) with
probability \(d_i/\delta\) and zero otherwise. A positive payment
splits the right range at its end. The first child takes tasks
ending no later than this end. On the shared range the second
child gets a nondecreasing allocation in multiples of \(g\), and
the first child gets the remainder. We use exactly the indices,
budget operations, ordering and omission rules of Section~\ref{game}.
There are no explicit tasks in this game. The large tasks are
handled by the graph.

\paragraph{Information added to the state.}
The state has responsibility for choosing the graph path on
\(R\) only. Store its two end vertices and a prescribed summary
of \(R\), and also a prescribed summary of \(L\). The latter carries
no graph reward. The root tries all possible right summaries
and has empty left range. Whenever a right range is cut into
successive pieces, guess the intermediate graph vertices and
summaries, requiring that they concatenate to the prescribed
data. For any piece given to no child, take a maximum reward
path with its prescribed data. This includes the case when
there are no tasks left, in which the whole remaining right
range is completed. These values can be found by a forward
dynamic program appending one threshold vector at a time and recording
the vertex and summary. Require realizability of every prescribed
right piece. Any such piece can always be completed by omitting
all its remaining tasks.

For a boundary task the last occurrences on \(L\) give the
threshold vectors on the suffix it uses. First occurrences on \(R\) give
the threshold vectors on its prefix. For an inner task first split off
the positions strictly before its start, as just described.
Then use first occurrences on the remaining range. These
operations decide both label tests exactly before the coin.
After an inner decision split off the start slot, which is not
in either subsequent right range. Its reward and any forgotten
prefix reward are paid once. A boundary decision without a
split keeps both summaries unchanged. After a split, the
shared part is the right range of the first child and the
left range of the second, so it receives the very same summary
in both roles. The second child's right range carries the
remaining suffix. All choices of subdivisions needed before
a coin are maximized outside its expectation. The remaining
subdivisions may be chosen after the coin.

By induction the realized path has all prescribed summaries.
In particular its choice in the first child can vary with the
coins there without changing the truth of a single suffix
test in the second child. The two initial child states are
fixed before either is played. For example, an interval
entering the second child through the shared range asks whether
a threshold vector occurs after its start on that range. Every realization
with the same last occurrence answers this query identically.
The second child does not optimize the path there a second time. Graph rewards add on disjoint
right ranges, even for chains split between different states.
This proves consistency of the reconstruction. A fixed
comparison path can be followed for every outcome by always
prescribing its actual vertices and summaries. Thus the
comparison in Section~\ref{comp} remains available.

\section{Proof for the selected profile}\label{analysis}

\subsection{Local comparison}
Use the fixed comparison tall chains with the splits just
described and the stored solutions in the intervening gaps.
Fix a block entry in this comparison. Higher entries may already
have been replaced by computed solutions. Write \(R_0\) for the
reward of this path, including any such substitutions.
Let \(P\) denote the comparison profit from tasks counted by \(S\)
with \(b_i\in[U,V)\) in this range. Use original side coordinates
for these tasks. Each satisfies \(h_i\le\tau b_i\le\beta w\).

On each side contract their vertical intervals by \(1-80a\)
about the corresponding outer edge and translate inwards by
a common random offset uniform in \([0,w)\). Omit tasks straddling
a grid line of the undilated cells. The probability of this event
is at most \(\beta\le a\) per task. At any slot let \(x\) be the
original available height on that side. The original task top
measured from the side is at most \(\min(x,b_i)\) because it
also fits at a tall task attaining the minimum. Its cell top before dilation is therefore at most \((1-80a)\min(x,b_i)+2w\): the random translation adds less than \(w\) and rounding the top to a cell boundary adds less than another \(w\). Write \(m_i(t)=\min(x,b_i)\) and \(k_i(t)=\min(c,b_i)\). Using \(U\le k_i(t)\), \(m_i(t)\le k_i(t)\) and \(w=aU\), the actual top is bounded by
\begin{align*}
  &2aU+(1+16a)((1-80a)m_i(t)+2w)\\
  &\quad=(1-80a)m_i(t)+16a(1-80a)m_i(t)+(4a+32a^2)U\\
  &\quad\le (1-80a)m_i(t)+(20a-1248a^2)k_i(t)\\
  &\quad\le (1-80a)m_i(t)+20ak_i(t).
\end{align*}
Here the penultimate inequality uses \(1-80a\ge0\).
The bound is at most \(b_i<V\) and at most
\((1-80a)x+39ac\). Thus the cell exists and its side test
succeeds, also on any substituted higher entry. A marked
slot of total \(b_i<V\) cannot be in such an entry, so the mark
test succeeds as well.

Keep translations losing at most \(aP\). The original demands
at a slot of one cell now have sum at most \(w/(1-80a)\)
by disjointness of the contracted intervals.

Independently sample the remaining tasks with probability
\(1-140a\). Reject a sampled task if the tentative load in its cell
at its start exceeds \(w\). In units of \(w\) the conditional mean
given its sampling is at most
\[
        (1-140a)/(1-80a)+\beta\le1-30a .
\]
The conditional variance is at most \(\beta\) since every other
summand has size at most \(\beta\) and their means sum to at most
one. Chebyshev's inequality gives rejection probability at most
\(\beta/(30a)^2\le a\). At any slot the latest starting survivor
there saw all the survivors active there in its start test.
Linearity of expectation gives retained profit at least
\((1-a)(1-140a)(1-a)P\ge(1-142a)P\) for some outcome,
with true load at most \(w\) per cell. These choices only establish
existence for the comparison. The normalized load after rounding
to \(d_i\) is at most \(1+g\).

\subsection{Loss and deterministic reconstruction}
Let \(G\) denote the maximizing expected total reward in the entry
before deletion, including graph rewards. Put
\(\pi=2\exp(-D^3/8)\). We use the comparison and fixed-slot
estimates from Lemmas~\ref{tail} and~\ref{miss}. For a comparison
task missed by the strategy, the discrepancy at its right end in
its cell has previously fallen to at most \(-a\). The probability
is at most \(\pi\). The comparison path can be maintained throughout.
Consequently
\[
                  G\ge R_0+(1-\pi)(1-142a)P .
\]
The martingale estimate uses only the per-slot charge bound
and the fact that a task and its cell are known before its coin.
Both hold for the graph extension. The geometric deletion argument
of Lemma~\ref{damage} uses only the order of the selected
tasks and their outcomes. Thus, before restoring protected tasks,
each cell has surviving load at most \((1+12a)w\). After restoration
the true load is at most \((1+14a)w\). Pad to this peak with dummy
tasks at a separate slot, all of height at most \(\rho(a)w\).
Appendix~\ref{sec:box} yields a packing of height at most
\((1+a)(1+14a)w\le(1+16a)w\), as required by the cell definition.

Write \(W_C\) for the fractional optimum of the unprotected
candidates of this entry \(C\), with true load bound \(w\).
For the first deletion test use its dual, with item prices
\(\alpha_i\) and slot prices \(\lambda_t\) for normalized demands
\(h_i/w\). A deleted unprotected task has all slots bad in its
cell, so its profit is at most its item price charged at its
start plus its incident slot prices times \(h_i/w\le d_i\).
The expected total loss estimated in this way is at most
\(3F\sqrt{\pi} W_C\), by the second moment bound of nine
for total selected small load and the probability bound \(\pi\)
for a bad slot, as in Section~\ref{profit}.

For the second test, the two conditional failure probabilities
after selection are at most \(\pi\) each. It is important to charge
only the local unprotected profit here. Let \(G_s\) denote the
expected profit before deletion of unprotected small tasks
chosen in this entry's own game, excluding graph rewards. Use the same
two penalties as in Section~\ref{profit}, counting second-test penalties
only for unprotected tasks. Graph rewards enter the additive
objective without penalty. The conditional expectation computation
is unchanged, since deterministic path completions make no
discrepancy increments and the two subplays are independent
conditional on their initial states. Its output has total value
at least
\begin{equation}\label{initial}
             G-2\pi G_s-3F\sqrt{\pi}W_C .
\end{equation}

We need to bound the term involving \(G_s\) without multiplying
the reward of a higher entry by a loss at every lower level.
For each unprotected candidate \(i\), let \(x_i\) be its probability
of selection at this entry. Condition just before the coin.
On each slot of \(I_i\) the conditional expected charge in the
chosen cell is \(d_i\), including a left payment when applicable.
This remains true for an adaptive policy since the task, cell
and right part are fixed before the coin. The total charge
in all cells is at most \(FK\) on every play. Hence for each \(t\),
\[
  \sum_{i:t\in I_i}(h_i/w)x_i
       \le \sum_{i:t\in I_i}d_i x_i\le FK ,
\]
where both sums are over unprotected candidates. It follows
that \(x/(FK)\) is feasible for \(W_C\) and \(G_s\le FK W_C\). Using \(K<2\) and \(\pi<1/4\) gives
a total penalty at most \(6F\sqrt{\pi}W_C\). By the estimate
in Section~\ref{finish} with \(T=D\), which applies since
\(F=2D^D\), we have \(6F\sqrt{\pi}\le a\). We have shown
that the deterministic entry value is at least
\begin{equation}\label{entry}
                  R_0+(1-143a)P-a W_C .
\end{equation}
In particular the coefficient of \(R_0\) equals one.

\subsection{Bounding the total loss over all capacity classes}
Use the fixed comparison of tall tasks and gaps and the tasks counted by \(S\).
One residue choice retains at least \((1-a)S\). For each block
take the maximal ranges with total \(c\ge U\). These ranges are
nested across successive blocks since the threshold increases.
Choose the corresponding higher entries in the lower graphs.
Their vertices agree at the ends. A retained task of bottleneck
\(b_i\in[U,V)\) belongs to one such range and satisfies
\(h_i\le\tau b_i\le\beta aU=\beta w\). Its interval includes a
marked total below \(V\), so its eligibility is preserved on substituting
the already computed higher entries. Graph rewards inside those
entries are included in their values. Applying~\eqref{entry}
successively on this comparison tree counts each graph reward
and each retained small profit once, with total error term
\(a\sum_C W_C\).

Fix one block, and let \(y\) be its optimizer for \(W(aw)\).
The union of optimal local solutions defining \(W_C\) for the
comparison ranges at this block has load at most \(w\), as these
ranges are disjoint. Call the union \(x\), extending by zeros.
It is supported on coordinates with \(y_i<1/2\). Consequently
\(y+x/2\) lies in the unit cube and has load at most
\((a+1/2)w\le w\). This proves
\[
           \sum_{C\text{ in block}} W_C\le2(W(w)-W(aw)).
\]
It is essential here to use the same optimizer \(y\) for
all disjoint comparison ranges of a block. Optimizing separately
on each range would not by itself give a difference of two
values of a single global function. The same global task
list defines \(W\) at every scale. Successive
widths differ by the factor \(D^D\), so the intervals \([aw,w]\)
have disjoint interiors. By monotonicity their increments sum to
at most \(W(a)\), since \(w\le a\).

Finally \(W(a)\le2\OPT\). Independently sample from an optimizer
and discard sampled tasks whose start load exceeds \(1/2\).
Conditional on selection the mean is at most \(a+\mu\), so the
probability of retention is at least \(1-2(a+\mu)\ge1/2\).
The latest-start argument gives peak at most \(1/2\).
Pad to that peak as before. Since \(\mu\le\rho(a)/4\), the
small-task algorithm packs the retained set in height at most
\((1+a)/2\le1\). This proves the claimed inequality. Summing
over blocks gives \(\sum_C W_C\le4\OPT\), and the outermost
longest path achieves at least
\[
       H+(1-2a)(M/2+I)+(1-143a)(1-a)S-4a\OPT .
\]
This implies~\eqref{profile}. The proof uses comparisons only
to lower bound the output. The algorithm tries all its choices
without knowing these comparisons.

\section{Running time and discussion}\label{runtime}

Let \(d_*\) be the smallest tried value of \(d\) and
\(\xi=ad_*/8\). Let \(q=q(a,\tau)\) be the level bound used
in Section~\ref{jam}. We can take
\[
 f(\varepsilon)=(1/\xi)^{O(D)}
        +O\big((q+1+d_*^{-2})(1+\tau^{-2})\big)+D^{O(D)} .
\]
Here constants counting geometric powers per task can be
absorbed in the first term. Indeed their count is
\(O(1+\tau^{-1}\log(1/\tau))\), independent of the bit length.

To enumerate the powers in Section~\ref{jam}, the bit length
of every scaled demand is polynomial in the input length
for fixed accuracy. A power between one and the largest
scaled capacity has exponent \(O_\tau(1+\LL)\) after using the
product of the input denominators and the denominator of \(r\).
Thus exact power comparisons cost polynomial bit time. The
restriction to powers close to a candidate demand is needed
to avoid raising the input bit length to the level bound.

The first term includes the \(D\) trials and all the calls on
time ranges, whose augmentation is at least \(\xi\). Indeed their
profit parameter is \(a\), so the exponent parameter \(T\) of
Theorem~\ref{main} is \(128D\), independently of \(\xi\).
As \(d_*=a^{1+14(D-1)}\), the first term is at most
\(D^{O(D^2)}\). The graph
for all large tasks has \(n^{O(1/d^2)}\) vertices and
transitions, by counting active tasks and their possible bottom
coordinates. The graph for tall tasks and gaps has polynomial
size in \(n,D\). There are at most
\(n^{O(q+1+d_*^{-2})}\) possible small coordinates apart
from the constant for geometric powers. At most \(O(1+\tau^{-2})\)
inherited and guessed tasks are stored at any one step, proving
the second bound. The integers after clearing denominators have
polynomial bit length. So do the powers defining anchors and
the coordinate differences for fixed accuracy.

Positive totals \(c\) have polynomial bit length. The number of
relevant class indices is polynomial in the bit length.
A block entry uses only its own graph and dedicated paths denoting
stored solutions. There are polynomially many entries per block
in the number of vertices and slots. References to preceding
tables suffice without copying their full graphs. The two
summaries cost \(n^{O(F^2)}\) choices and each subdivision
guesses only a constant number of summaries and graph vertices.
This fits within the game bound \(n^{D^{O(D)}}\).

Stored solutions after extraction have rewards that are sums of
distinct input profits. The graph rewards introduce no iterated
probability denominators. Each new game uses only local coins.
All linear programs, conditional expectations and path computations
therefore have polynomial bit cost per operation in the parameters
specified above. This completes the proof of Theorem~\ref{uniform}.

\section{Uniform integral capacity: a \texorpdfstring{\(3/2+\varepsilon\)}{3/2+epsilon} approximation}\label{sec:integral}
We strengthen the uniform-capacity guarantee for integral demands and polynomially bounded integral capacity. We use the comparison profits \((H,M,I,J,S)\) and the cut and profile guarantees from Section~\ref{choices}. It suffices to obtain an additional solution of profit at least \(H+M+J\), up to a sufficiently small additive error. The construction below achieves this by considering tasks that are large relative to the available space on both sides simultaneously.

\subsection{Minimum-free-height separators}
The following new construction simultaneously handles both sides, with a dependence on the numerical range. Consider a finite layered graph of available lower and upper bands (measured inwards from their respective outer edges), with additive rewards. The bands are disjoint at every transition. Some transitions are marked and have total free height \(c\), equal to the sum of their two band heights. An additional task must be wholly contained in one band throughout its interval at a fixed address from a finite supplied list and must meet a mark. A comparison task of class \(J\) has demand greater than \(\tau\) times the minimum marked total on its interval.

Let \(L_c\) be the number of distinct dyadic classes \([2^j,2^{j+1})\), \(j\in\mathbb Z\), containing positive marked totals in the graph. Let \(N\ge2\) bound the graph size, the number of tasks, and the total size of their supplied address lists. We show that the extra tasks of class \(J\) can be selected on both sides, with the appropriate comparison guarantee, in \(N^{O(1+L_c/\tau)}\) table operations. The two central observations are as follows.

\paragraph{New tasks through a minimum-total slot.}
In an interval \(Q\), consider a comparison path and a marked slot \(t\) of smallest marked total \(c\). Every new comparison task is wholly contained in \(Q\). Its own minimum marked total is at least \(c\). If it covers \(t\), its demand is greater than \(\tau c\). The new tasks covering \(t\) fit into the two disjoint bands there, so fewer than \(1/\tau\) of them cover \(t\) when \(c>0\), and none when \(c=0\). Importantly, this count is independent of the chosen side.

\paragraph{Inherited tasks through a boundary.}
An inherited task was selected at a removed marked slot outside the current interval. In the description of that task store its original selecting slot and the dyadic class of the marked total there. These data are not an address: the side and address are stored separately. A task selected at a positive total in \([2^j,2^{j+1})\) must have demand greater than \(\tau2^j\). Consider all inherited tasks of that class whose selecting slots lie to the left of the current interval and whose intervals enter it. Of their selecting slots choose the rightmost, denoted by \(t'\). Every task in this group covers \(t'\): its own selecting slot is no later than \(t'\), and its interval reaches the current range. All fit there in total free height less than \(2^{j+1}\). Hence fewer than \(2/\tau\) of them exist. The same argument uses the leftmost selecting slot for tasks entering from the right. Thus at most
\[
                 B_c=2L_c\lceil2/\tau\rceil
\]
inherited tasks are needed. This bound is valid for the comparison even when the totals increase arbitrarily along a recursion trace; it does not assert a constant bound independent of \(L_c\).

\begin{lemma}\label{lem:minmark}
In the finite graph and address-list setting above, a feasible graph path and additional tasks of reward at least that of every comparison whose additional tasks have the relative-demand property and prescribed addresses can be computed in \(N^{O(1+L_c/\tau)}\) table operations, with polynomial bit cost per operation.
\end{lemma}
\begin{proof}
A table entry specifies an interval \(Q\), the graph vertices immediately before and after it, a lower bound \(c_0\) on marked totals within \(Q\), and at most \(B_c\) inherited tasks with selecting slots, dyadic classes, sides and addresses. Every inherited task intersects \(Q\) and was selected at a slot outside it. Require every transition to satisfy all active inherited address constraints and every marked total to be at least \(c_0\). The value counts only profits of newly selected tasks and graph rewards inside \(Q\). At the root the inherited list is empty and \(c_0=0\).

One option is to select no new task and optimize a path satisfying the stated constraints by a longest-path calculation in the layered graph. The alternative is to guess a marked transition at \(t\in Q\) with total \(c\ge c_0\), and enumerate at most \(\lceil1/\tau\rceil\) new tasks through \(t\), their sides and their listed addresses. Require each to be wholly contained in \(Q\), have demand greater than \(\tau c\), and satisfy mutual disjointness and disjointness from inherited tasks on every overlap. Check all active tops at \(t\). For \(c=0\), no new task can pass this test. Recurse on the ranges strictly left and right of \(t\) with matching vertices, lower bound \(c\), and all intersecting inherited and new tasks (with clipped testing ranges but unchanged identities and addresses). Reject a child if its list exceeds \(B_c\). Add the new profits, the marked-transition reward and the child values. A marked cut with no new task is allowed. An empty interval requires matching vertices and has zero value. Every transition shortens the interval.

Soundness follows by induction: the children use disjoint time ranges, the selected and inherited tasks are checked at the cut and on all their remaining lifetimes, and tasks fixed at a removed slot cannot be selected again. All selected tasks meet a mark; path rewards are counted once. To prove completeness, follow a fixed comparison path. If no new comparison task remains, use the longest-path option. Otherwise choose a marked transition of minimum total in the range. Guess all new comparison tasks crossing it; the new-task count above applies. Every inherited list in this comparison fits by the dyadic-class argument. All remaining comparison tasks are wholly contained in a child, and every marked transition there satisfies the inherited lower bound. Induction therefore gives the comparison reward. The supply of selecting slots, classes, lower bound values, graph vertices, task identities and addresses has size polynomial in \(N\). The lists contain at most \(B_c\) entries and the new guesses at most \(\lceil1/\tau\rceil\), proving the stated complexity. For \(L_c=0\) no positive-demand comparison task meets a positive marked total, and the longest-path calculation alone suffices.
\end{proof}

\subsection{A \texorpdfstring{\(3/2+\varepsilon\)}{3/2+epsilon} guarantee with numerical dependence}
We apply Lemma~\ref{lem:minmark} to integral demands and common integral capacity \(C\ge1\). Normalize heights by \(C\). Recall the thresholds of Section~\ref{choices}. In a fixed trial, enumerate a graph of all tall and medium tasks as in Section~\ref{choices}, except that every bottom coordinate in \(\{0,1/C,\ldots,1\}\) is offered. There are at most \(\lceil1/d\rceil\) active large tasks, so the graph size is \((nC)^{O(1+1/d)}\). Use the available lower band of height equal to the minimum active large bottom, clipped to \(r\); use the upper band of height equal to one minus the largest active large top, also clipped to \(r\). If no large task is active, use \(r\) on each side. The two bands are disjoint. At a marked slot only the tall task is large and active; the clipping does not reduce either free height since their sum is \(1-h_i\le r\). Hence the marked total is \(1-h_i\), an integer multiple of \(1/C\), and there are at most \(1+\lceil\log_2 C\rceil\) positive dyadic classes.

Every integral instance has an optimal placement on the original integer grid: rounding each bottom down preserves \(x+h\le y\) when \(h\) is integral and preserves the capacity constraint. For the normalized comparison this yields bottoms and tops on the grid of step \(1/C\). The large tasks and their positions are offered in the graph; every task of class \(J\) stays in its original outer band as proved in Section~\ref{choices}. On its respective side its address (distance from the outer edge) lies on the grid and can be offered. These tasks have demand greater than \(\tau\) times their minimum marked total; this is precisely the relative-demand condition required by Lemma~\ref{lem:minmark}. The lemma therefore gives the fifth guarantee \(H+M+J\) without further loss. Combining with the cut and profile guarantees yields
\[
 3Z\ge 2(H+M+I+J+S)-158a\OPT\ge(2-162a)\OPT .
\]
Since \(a\le\varepsilon/10^4\), this proves a \((3/2+\varepsilon)\)-approximation. The bound is deterministic. The runtime of this additional construction, including all trials, is bounded by
\[
 \LL^{O(1)}(nC)^{O((1+d_*^{-1})(1+(1+\log(2C))/\tau))},
\]
where \(d_*\) is the smallest demand threshold tried. Adding the time of the previous uniform-capacity algorithm proves the following result.

\begin{theorem}\label{thm:quasipoly}
For integral demands and a common integral capacity \(C\ge1\), there is a deterministic \((3/2+\varepsilon)\)-approximation in \(\LL^{O(1)}(nC)^{g(\varepsilon)(1+\log(2C))}\) bit operations for a computable function \(g\). In particular, if \(C\) is polynomially bounded in \(n\), then the running time is quasipolynomial in \(n\) for fixed \(\varepsilon\).
\end{theorem}

The theorem does not establish a polynomial-time approximation of this ratio for general uniform capacities.

\section{Conclusions}
For arbitrary capacities the game maintains a constant number
of budget changes per cell for fixed accuracies. Separating a
zero numerical charge from the geometric use of an address is
what allows large and small tasks to participate in one game.
For uniform capacities the graph construction also selects
the free heights on both sides of a tall rectangle. The
profile substitution requires a common scale for the two
sides and a positive share of the free height on each side.

The four estimates alone cannot improve the leading constant
\(5/3\). In the order \((H,M,I,J,S)\), the nonnegative vector
\((2,0,0,2,1)\) has total five and gives value three in every
row of the table in Section~\ref{choices} before error terms.
This is a limitation of the four inequalities. We do not
assert that the vector is a worst-case instance.
Theorem~\ref{thm:quasipoly} retains profit on both sides for large relative demands with a numerical dependence. Can one reach \(3/2+\varepsilon\) in polynomial time for general uniform capacities? Can one handle arbitrary
capacity profiles without augmentation by a similar decomposition?

For dynamic storage allocation every task must be packed and the
objective is minimum height. There are two separate uses of
profit loss even at uniform capacity. Choosing the cell width
may exclude intermediate demands, and the conversion of a play
may delete small tasks. Low total profit does not bound the
maximum simultaneous demand of the deleted tasks. For instance,
with unit profits one may lose all tasks on one of many disjoint
copies of the same instance while losing only a small fraction
of the profit. Thus Theorem~\ref{main} alone gives no PTAS for
mandatory dynamic storage allocation.

Two remaining questions are whether the accuracy dependence can
be reduced further and whether the deletions can be replaced
by a procedure that controls simultaneous lost demand. The
second question is important even when there is just one copy.

\paragraph{Funding.}
Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research
Foundation) -- Project number 453769249,
\href{https://gepris.dfg.de/project/453769249/8?lang=en}
{\emph{Fine-grained complexity and algorithms for scheduling and packing}}.

\paragraph{AI Use.}
The author obtained the two main results on the storage allocation problem using ChatGPT Astra 6.3. AI assistance was also used in developing the mathematical arguments and in combining and editing the manuscripts. The author is responsible for the contents of the manuscript.

\clearpage
\appendix
\section{A pointwise bound for small requests}
\label{sec:box}

We give the small-request algorithm used in Section~\ref{alg}.
It is enough to use the elementary estimate below. For an
instance \(X\) let \(L_X(t)\) denote its load at a slot \(t\), put \(L=\max_t L_X(t)\), and let
\(h\) be its maximum height. A box is a new request with an internal
packing of some original requests, all contained in its lifetime.
Replacing a box in a packing by that internal packing keeps every
original address fixed over its whole lifetime.

\begin{theorem}\label{thm:box}
For every integer \(p\ge 2\) there is a deterministic algorithm
polynomial in the bit length and in \(p\) producing boxes of common
height \(2ph\) whose load satisfies
\[
    L_{\rm boxes}(t)\le (1+O(1/p)) L_X(t)
                   +O\big(hp^4\log(2p)\big)
                 \quad\text{at every slot }t .
\]
Consequently, writing \(x=h/L\) for a nonempty instance, we can
construct a packing of height
\[
                 L\left(1+O\big((x\log(2/x))^{1/5}\big)\right).
\]
\end{theorem}

The published estimate in \cite{bk} has relative error \(O(x^{1/7})\).
The unit-height boxing step below follows the strip grouping and
free-space recursion of Buchsbaum et al.~\cite{bk}. We include its
proof, with a slack logarithmic factor, to make the quantitative
dependence and the algorithm for rational heights explicit. Our
change in the reduction to equal heights is to round in each dyadic
band to reciprocals of the same consecutive integers and carry
pairs up the bands. Only the final step needs groups of more than
two units.

\begin{lemma}[Unit boxing, cf.~\cite{bk}]\label{lem:unit}
For unit requests and integers \(b,s\ge2\), one can construct boxes
of height \(b\) with
\[
    L_{\rm boxes}(t)\le(1+4/s)L_{\rm in}(t)
                +O(bs^2\log(2bs))
\]
in time polynomial in the input length, \(b\) and \(s\).
\end{lemma}
\begin{proof}
First consider a family \(Y\) through a common slot. Set aside the
first \(bs^2\) jobs by increasing start and then the first \(bs^2\)
remaining jobs by decreasing last slot, or as many as are available.
On the rest alternate two operations. Take the next \(bs\) remaining
jobs with earliest starts and group them by decreasing last slot
in batches of \(b\). Then take \(bs\) remaining jobs with latest last
slots and group them by increasing start in batches of \(b\).
A final strip or batch can be short. Give each batch one box on its
temporal hull, with one row per job.

At a slot before the common slot let \(z\) be the number of active
jobs of \(Y\). If no box is active there is no waste. Otherwise
\(z\ge bs^2\). Among strips taken by earliest start at most one
has both started and unstarted members, with the possibility of
one short final strip in place of that strip. Its waste is at
most \(bs\). Each intervening strip taken by latest end wastes at
most \(b\) because it is grouped by start. The number of such strips
contributing is at most \(z/(bs)+1\), since before a later strip
can contribute all earlier earliest-start strips must have started,
apart from possibly the last preceding one. Total waste is thus at
most \(bs+b(z/(bs)+1)\le 4z/s\). After the common slot interchange
starts and ends. In that order a strip selected by earliest start
can precede the first latest-end strip, giving at most \(z/(bs)+2\)
strips grouped by the relevant endpoint, still within \(4z/s\).
The pivot itself satisfies the same estimate. Waste here means
box load minus the number of active jobs actually put in these
boxes. The two sets taken aside are called residual jobs.

We next explain how to accommodate residual jobs without paying
the additive cost at each recursion depth. In a range of consecutive
slots keep the unit rows of previously opened auxiliary boxes
spanning that range. Some row portions are already occupied.
Call a row free throughout the range a spanning free row.
At the root there are none. Mark every slot where the occupation
indicator of any inherited row differs from the previous slot in the
range. Also mark a slot of a remaining job if the range contains
any jobs. Let \(q\) be the number of distinct marks. Assign jobs
hitting marks to cohorts by a balanced binary recursion on the
ordered marks: take all jobs covering the middle mark, then
continue separately on the two sides. Unassigned jobs lie in
the gaps between marks, including the two end gaps. At a fixed
slot at most \(1+\lceil\log_2(q+1)\rceil\) cohorts can contribute.
Apply the common-slot procedure to each cohort. The union of
residual jobs at this node has peak \(r\) at most
\[
            2bs^2(1+\lceil\log_2(q+1)\rceil).
\]
Color these jobs into \(r\) unit rows by interval coloring.
Process jobs in order of start, assigning a free row each time.
If none were free, the new job and the \(r\) occupants would
contradict the peak bound. The same procedure works for equal
heights after scaling. Reuse
spanning free rows first. If there are too few, open just enough
new auxiliary boxes of height \(b\) on this entire range. Recurse
independently on the nonempty gaps.

Here are the bounds that justify this construction. Inside a child
gap, every row inherited before the current node has constant
occupation before the new coloring, by the choice of marks.
Only the \(r\) rows used now can have nonconstant occupation there.
In each of them the new jobs meet marks outside the gap, so their
union in the gap is a prefix and a suffix. Hence the child has
at most \(2r+1\) marks, counting the extra progress mark. Starting
with one mark, the recurrence gives
\(r\le R_0=64bs^2\lceil\log_2(2bs^2)\rceil\) throughout. Indeed
\(2bs^2(1+\lceil\log_2(2R_0+2)\rceil)\le R_0\).
At any node where boxes open, previously nonconstant rows account
for at most \(R_0\) vacant units at a slot. The spanning free rows
and newly opened rows together number at most \(r+b\).
Previously fully occupied rows have no waste. At a node with no
opening the auxiliary waste cannot increase. It is therefore at
most \(2R_0+b\) at each slot, by considering the last opening on
its path. Indeed the only inherited rows with nonconstant
occupation are among the at most \(R_0\) rows colored in the
parent. Opening a new box means that the old spanning free
count was less than \(r\) and rounding the deficit to whole
boxes adds fewer than \(b\) rows. Common-slot waste sums to at most \(4L_{\rm in}(t)/s\)
since cohorts are disjoint as job sets. Each nonempty call removes
a job, so the construction is polynomial. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:box}]
Let \(B_*=2ph\). For height \(v\), choose the unique integer \(j\ge0\)
with \(h/2^{j+1}<v\le h/2^j\) and put
\[
    k=\left\lfloor\frac{B_*}{2^jv}\right\rfloor,
    \qquad v'=\frac{B_*}{2^j k}.
\]
Then \(2p\le k<4p\). Writing \(s_0=B_*/(2^jv)\), we have \(k\le s_0<k+1\), hence \(v'/v=s_0/k<1+1/k\le1+1/(2p)\). In particular \(v\le v'\le(1+1/(2p))v\).
Process bands in decreasing order of \(j\). In band \(j\ge1\),
for each \(k\) combine all objects of that type, including boxes
from the preceding operation, by Lemma~\ref{lem:unit} in units
\(B_*/(2^jk)\) with
\[
                    b=2,\qquad s=p(j+1)^2.
\]
The outputs are exactly of type \((j-1,k)\), with no further
rounding. At band zero use \(b=k\) and \(s=p\) for each \(k\) in
units \(B_*/k\). The final boxes have height \(B_*\).

A simultaneous transformation of disjoint classes multiplies
the total profile by at most the largest class multiplier, with
the additive errors summed. Thus the total multiplier, including
initial rounding, is bounded by
\[
 (1+1/(2p))\prod_{j\ge0}\left(1+\frac{4}{p(j+1)^2}\right)
 \le \exp(8/p)=1+O(1/p).
\]
Likewise every additive error is amplified by at most this
constant. Since \(\sum_{k=2p}^{4p-1}1/k\le1\), all positive
bands together add at most
\[
 O\left(B_*p^2\sum_{j\ge1}
       2^{-j}(j+1)^4\log(2p(j+1))\right)
     =O(B_*p^2\log(2p)).
\]
At band zero the error per \(k\) is \(O(B_*p^2\log(2p))\),
so this last step costs \(O(hp^4\log(2p))\) over all \(k\).
The number of bands is polynomial in the binary input length.
Every nonempty box contains a job or a previous box, so the
object count does not increase in a pass. Empty boxes can be
removed. The procedure is polynomial in the claimed parameters.
Equal-height interval coloring realizes the final peak exactly,
and expanding the boxes gives the placement. Take
\(p\) within a factor two of
\(\max\{2,(1/(x\log_2(2/x)))^{1/5}\}\), using an integer estimate
of the logarithm. Since \(1/x\le n\), this choice is polynomially
bounded. Substitution proves the second assertion.
\end{proof}

\subsection*{Choosing the small-request threshold}
For the threshold used in the algorithms, let \(a=1/D\) for an integer \(D\ge128\), and take \(p=32D=32/a\). Then \(\exp(8/p)\le1+a/2\).
The unit proof bounds the additive cost, in units of the output height, by
\(128s^2\lceil\log_2(2bs^2)\rceil+1\). We keep the logarithm rather than bounding it by a polynomial. Write \(L_p=\lceil\log_2(2p)\rceil\). At band zero, \(s=p\), \(b=k<4p\), so the logarithm is at most \(4L_p\). The total error before subsequent multiplication is at most \(2052hp^4L_p\), since there are \(2p\) classes, the output height is \(2ph\), and the error per output-height unit is at most \(513p^2L_p\).

At band \(j\ge1\), put \(b=2\) and \(s=p(j+1)^2\). The logarithm is bounded by \(4(j+1)L_p\), using \(\log_2(j+1)\le j\). The output height in class \(k\) is \(2B_*2^{-j}/k\), where \(B_*=2ph\). Since \(\sum_{k=2p}^{4p-1}1/k\le1\), the positive bands contribute at most
\[
 1026B_*p^2L_p\sum_{j\ge1}2^{-j}(j+1)^5
 \le 1026B_*p^2L_p\,5!\,2^6.
\]
Here \((j+1)^5\le5!\binom{j+5}{5}\) and the binomial series has sum \(2^6\) after multiplication by \(2^{-j}\). Each additive error is amplified by at most \(\exp(8/p)\le2\) for our choice \(p=32D\). The combined additive term is therefore bounded above by \(10^8hp^4 L_p\).

Consequently we may use the explicit threshold
\[
       \rho(a)=\frac{a}{2\cdot10^8(32D)^4\lceil\log_2(64D)\rceil}.
\]
If \(h\le\rho(a)L\), the additive term is at most \(aL/2\), and the multiplicative part is at most \((1+a/2)L\). This is sufficient for a packing of height \((1+a)L\). In particular \(\rho(a)=\Theta(a^5/\log(1/a))\). It exceeds the previous conservative choice \(a^8/(2\cdot10^{13}\cdot32^7)\) because \(10^8p^4L_p\le10^{13}p^7\). Also \(\rho(a)\le a^5\), so the choice of \(\beta\) and the original concentration and grid estimates remain valid. The improved threshold decreases the needed width ratio to \(O(D^6\log D)\); the theorem's stated asymptotic running-time form does not change.

\end{document}